\documentclass[10pt,reqno]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\NN}{\mathbb{N}_0}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\problem}[1]{\smallskip\noindent\textbf{Problem #1.}}

\begin{document}

\title{String amplitude residues along kinematic curves}
\author{K. Srinivasa Raghava}
\address{Pie Mathematics Association, Chennai, India}
\email{srinivasaraghavak@gmail.com}
\subjclass[2020]{Primary 81T30; Secondary 11M41, 33B15, 33C05, 41A21}
\keywords{string amplitude, Veneziano amplitude, Virasoro--Shapiro amplitude, partial fraction expansion, dispersion relation, truncation error, rational approximation to $\pi$}

\begin{abstract}
At each massive pole of the four-point tree amplitudes of the open and of the closed superstring, the residue is a polynomial in the momentum transfer. We study these residues when the momentum transfer varies with the mass level along a hyperbola, along a general analytic curve, or at fixed scattering angle, and we address five questions that arise when the amplitudes are truncated, bounded, or reconstructed from their residues. First, we prove a partial fraction expansion of the open amplitude with two independent shift parameters, derive exact sum rules relating the residues of the two channels, and determine the error made when the expansion is cut at level $N$. For a fixed common shift $\eta$ the error is $O(N^{-\re\eta-1})$, improving to $O(N^{-\eta-2})$ when $\eta$ is a positive integer. For a shift $\eta=\kappa N$ proportional to the cutoff, the error has an explicit oscillatory leading term on the scale $\rho^N N^{-5/2}$. The best exponential rate within this family occurs at $\kappa=1$, where the scale is $2^{-N}N^{-5/2}$ and the leading factor stays away from zero along a subsequence. Second, the Taylor expansion of the curve at high levels can be recovered from the poles of a Dirichlet series formed from the residues: a momentum transfer that varies with the level produces poles of increasing order, and a squared logarithm in the associated theta series. Third, at fixed momentum transfer two low-energy coefficients give sharp two-sided bounds for the sum over all levels above a cutoff, and we compute the leading term of this sum near a negative integer momentum transfer, where all but finitely many residues vanish. Fourth, at fixed angle we determine the range of validity of the Regge behaviour of the residues, show that high moments of the closed-string residues determine the angle up to crossing, and locate the singularity of the Borel transform of the corresponding theta series. Fifth, as a test case we obtain three families of rational approximations to $\pi$ with explicit error bounds, of orders $2^{-N}$, $8^{-N}$ and $9^{-N}$ in the number $N$ of mass levels.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Setting}
The four-point tree amplitudes of massless states of the open and of the closed superstring are, after removal of the kinematic prefactors that carry the polarizations \cite{Veneziano,Virasoro,Shapiro,KobaNielsen,GreenWen},
\begin{equation}\label{eq:amps}
M(s,t)=\frac{\Gamma(-s)\Gamma(-t)}{\Gamma(1-s-t)},\qquad
M_{\cl}(s,t)=\frac{\Gamma(-s)\Gamma(-t)\Gamma(-w)}{\Gamma(1+s)\Gamma(1+t)\Gamma(1+w)},\qquad w=-s-t .
\end{equation}
The variables $s$, $t$ and $w$ are dimensionless Mandelstam invariants, with the sign conventions of \cite{SahaSinha,GreenWen}. We call $t$ the momentum transfer, or the transfer for short. Each amplitude is written in its own units, so that both have their poles at $s=n$ for $n=0,1,2,\dots$; the integer $n$ is the mass level. Put
\begin{equation}\label{eq:Rn}
R_n(t)=\frac{(1+t)_{n-1}}{n!}\quad(n\ge1),\qquad R_0(t)=\frac1t ,
\end{equation}
where $(a)_j=a(a+1)\cdots(a+j-1)$ and $(a)_0=1$. The recurrence of the gamma function gives
\begin{equation}\label{eq:res}
\Res_{s=n}M(s,t)=R_n(t),\qquad \Res_{s=n}M_{\cl}(s,t)=R_n(t)^2 ,
\end{equation}
so the closed residue is the square of the open one, in agreement with the relation of \cite{KLT}. For $n\ge1$ the residue is a polynomial in $t$.

Throughout, the residue is taken in $s$ at fixed $t$, and only afterwards is $t$ allowed to depend on the level. We write $t_n$ for the transfer at level $n$ and consider
\[
t_n=\tau,\qquad t_n=\tau+\frac{p}{n+\eta},\qquad t_n=\beta-an\quad(0<a<1).
\]
In the first case the transfer is fixed. In the second, $(n,t_n)$ is the point where the hyperbola $(s+\eta)(t-\tau)=p$ in the $(s,t)$ plane meets the pole line $s=n$. In the third, $t/s\to-a$, which corresponds to scattering at a fixed angle. Section~\ref{sec:curve} allows any curve $t_n=\tau+f(1/n)$ with $f$ analytic at the origin. We refer to such curves in the $(s,t)$ plane as kinematic curves.

One estimate is used repeatedly. Uniformly for $a,b$ in compact sets and $|\arg z|\le\pi-\delta$ \cite[5.11.13]{DLMF},
\begin{equation}\label{eq:gratio}
\frac{\Gamma(z+a)}{\Gamma(z+b)}=z^{a-b}\bigl(1+O(|z|^{-1})\bigr),\qquad |z|\to\infty .
\end{equation}
Since $R_n(t)=\Gamma(n+t)/(\Gamma(1+t)\,n!)$ and $1/\Gamma$ is entire, it follows that
\begin{equation}\label{eq:Rasym}
R_n(t)=\frac{n^{t-1}}{\Gamma(1+t)}\bigl(1+O(n^{-1})\bigr)\qquad(n\to\infty),
\end{equation}
uniformly for $t$ in compact sets. This is the Regge behaviour of the residues.

\subsection{Problems and results}
The paper is organized around five problems.

\problem{1 (truncation of a partial fraction expansion)}
Saha and Sinha \cite{SahaSinha} wrote $M$ as a sum over the poles of both channels with polynomial residues, together with terms without poles (contact terms, in the language of field theory). The representation depends on a free parameter, which enters as a shift of the variables, and it can be cut at a mass level $N$. How large is the error, and how should the shift be chosen? Section~\ref{sec:pf} proves the expansion with two independent shifts (Theorem~\ref{thm:twoshift}), rewrites it for equal shifts as a dispersion relation in one variable on a hyperbola (Corollary~\ref{cor:onevar}), and derives exact sum rules between the residues of the two channels (Corollary~\ref{cor:sumrules}); these are the integer cases of an identity for a Mellin transform taken along the hyperbola (Proposition~\ref{prop:mellin}). For fixed shifts the truncation error decays like a power of $N$ (Theorem~\ref{thm:fixed}). For equal shifts $\kappa N$ the normalized error at scale $\rho^N N^{-5/2}$ is a bounded oscillatory factor plus $o(1)$, where $\rho=\rho(\kappa/(1+\kappa))$ (Theorem~\ref{thm:propshift}). Within this family the best exponential rate is achieved at $\kappa=1$, when the shift equals the cutoff and $\rho=\tfrac12$. The leading factor stays away from zero along a subsequence.

\problem{2 (recovering the curve)}
Suppose the residues $R_n(t_n)$ are known, but the curve $t_n=\tau+f(1/n)$ is not. Section~\ref{sec:curve} shows that a Dirichlet series formed from the residues has poles at $z=1,0,-1,\dots$, and that the generating series of its Laurent coefficients satisfy $H_j=H_0\,(mf)^j$ (Theorem~\ref{thm:poles}). These coefficients therefore determine the Taylor series of $f$. On a hyperbola three Laurent coefficients give $p$ and $\eta$ (Corollary~\ref{cor:hyperbola}), and the associated theta series has a term $\tfrac14 mp\log^2(\pi x)$ (Corollary~\ref{cor:theta}). Proposition~\ref{prop:integer} concerns positive integer transfer: there the zeta-regularized moments of the residues depend on the order in which the transfer and the variable of the Dirichlet series are specialized.

\problem{3 (the levels above a cutoff)}
For the closed string at fixed transfer the amplitude satisfies a dispersion relation in the energy variable, which can be cut at any level (Proposition~\ref{prop:disp}). Suppose the pole positions are known but the residues above level $N$ are not, apart from their contribution to two low-energy coefficients. Theorem~\ref{thm:heavy} gives sharp two-sided bounds for the contribution of all those levels to the amplitude. At a transfer $t=-r$, with $r$ a positive integer, every residue above level $r$ has a double zero; this is the level truncation of \cite{CHR}. Theorem~\ref{thm:leveltrunc} computes the sum over all those levels to leading order as the transfer moves away from $-r$.

\problem{4 (fixed angle)}
At fixed angle the residues decay like $\rho(a)^n$ (Proposition~\ref{prop:fa}), which is the counterpart, for a single level, of the exponential decay of the amplitude found in \cite{GrossMende}, and their generating function is a generalized binomial series (Proposition~\ref{prop:gf}). Section~\ref{sec:angle} answers three questions. Up to which transfer is the Regge behaviour \eqref{eq:Rasym} a valid approximation? Proposition~\ref{prop:range} gives an inequality showing that the answer is $|t|\ll\sqrt n$. Do the residues determine the angle? Theorem~\ref{thm:angle} shows that the high moments of the closed-string residues determine $(a,\beta)$ up to crossing. How is the angle reflected in the theta series of the residues? Theorem~\ref{thm:borel} shows that its expansion at the origin diverges and that its Borel transform has a single singularity on its circle of convergence, at a point determined by $\rho(a)$.

\problem{5 (a test case)}
The value $M(-\tfrac12,-\tfrac12)=\pi$ turned the Saha--Sinha representation into a series for $\pi$ \cite{SahaSinha}. Section~\ref{sec:pi} uses the results above to produce rational approximations to $\pi$ with explicit error bounds. The partial fraction series with shift equal to the cutoff has error below $2^{1-N}/N$ (Theorem~\ref{thm:piSS}). Interpolation of the amplitude between its rational values on a hyperbola gives two-sided bounds of order $4^{-N}$ on a fixed hyperbola, and bounds of order $8^{-N}$, on alternating sides of $\pi$, on a hyperbola that depends on $N$ (Theorem~\ref{thm:interp}, Corollaries~\ref{cor:fixedhyp} and~\ref{cor:hypN}). Sums of closed-string residues at half-integer transfer give series of positive rational numbers; when the transfer grows in proportion to the cutoff, the error is of order $9^{-N}$ at best (Theorem~\ref{thm:closedpi}).

\subsection{Relation to earlier work}
The expansion with one shift is due to Saha and Sinha \cite{SahaSinha}. Rosengren \cite{Rosengren} gave rigorous proofs and several generalizations, all with a single shift and without an estimate of the truncation error. A crossing-symmetric dispersion relation with a free parameter, which yields series of this type for the Veneziano and Virasoro--Shapiro amplitudes, is derived in \cite{BSS}, and crossing-symmetric dispersion relations are studied in \cite{SinhaZahed,MGGZ}. Remmen \cite{Remmen} studied the Mellin transform of the superstring amplitude in the energy at fixed momentum transfer. Our Mellin transform is taken along a hyperbola, and our Dirichlet series run over the levels. Dirichlet series with binomial coefficients also occur in the theory of multiple zeta functions \cite{Young}. Positivity conditions on the low-energy coefficients of tree-level superstring amplitudes, in the form of Hankel determinants, were derived in \cite{GreenWen}, and the moment-problem approach to positivity bounds and to the reconstruction of the spectrum is developed in \cite{WanZhou}. Our extremal problem is different: the pole positions and two moments are fixed, and the nonnegative weights vary. Level truncation, with the double zeros of the closed-string residues, is one of the conditions from which the amplitude is reconstructed in \cite{CHR}. The generating function of the fixed-angle residues is a classical generalized binomial series \cite{GKP}. General results on interpolation with prescribed poles are in \cite{CalleLopez}, on Borel summability of formal solutions of the heat equation in \cite{LMS}, and on hypergeometric sums with harmonic numbers in \cite{ChuCampbell}.

\subsection{Notation}
We write $\NN=\{0,1,2,\dots\}$. Empty sums are zero and empty products are one. The digamma function is $\psi=\Gamma'/\Gamma$, and $\gamma$ is Euler's constant. Powers of positive numbers are defined with the real logarithm. One function appears in three places and gets a name:
\begin{equation}\label{eq:rho}
\rho(v)=v^v(1-v)^{1-v}\qquad(0<v<1).
\end{equation}
It satisfies $\tfrac12\le\rho(v)<1$, with equality only at $v=\tfrac12$.

\section{A partial fraction expansion with two shifts}\label{sec:pf}

\subsection{The expansion}

\begin{theorem}\label{thm:twoshift}
Let $\eta_1,\eta_2\in\CC$ with $\re\eta_1>-2$, $\eta_1\ne-1$ and $\re\eta_2>-1$, and let $s,t\in\CC\setminus\NN$. Put
\[
p=(s+\eta_1)(t+\eta_2),\qquad t_n=\frac{p}{n+\eta_1}-\eta_2,\qquad s_n=\frac{p}{n+\eta_2}-\eta_1 .
\]
Then
\begin{equation}\label{eq:twoshift}
M(s,t)=\frac1{st}+\sum_{n\ge1}\left\{\frac{R_n(t_n)}{s-n}+R_n(s_n)\left(\frac1{t-n}+\frac1{n+\eta_2}\right)\right\},
\end{equation}
and the series converges absolutely, locally uniformly in $(s,t,\eta_1,\eta_2)$.
\end{theorem}

The points $(n,t_n)$ and $(s_n,n)$ are the intersections of the hyperbola $(s+\eta_1)(t+\eta_2)=p$ through the given point with the pole lines of the two channels. For $\eta_1=\eta_2$ this is the expansion of \cite{SahaSinha,Rosengren}. Exchanging $(s,\eta_1)$ with $(t,\eta_2)$ gives a second expansion, in which the term without pole is $R_n(t_n)/(n+\eta_1)$.

\begin{proof}
\emph{Convergence.} By \eqref{eq:Rasym}, $R_n(t_n)=O(n^{-\re\eta_2-1})$ and $R_n(s_n)=O(n^{-\re\eta_1-1})$ locally uniformly, because $t_n=-\eta_2+O(1/n)$ and $n^{O(1/n)}$ is bounded. Since
\[
\frac1{t-n}+\frac1{n+\eta_2}=\frac{t+\eta_2}{(t-n)(n+\eta_2)}=O(n^{-2}),
\]
the general term is $O(n^{-\re\eta_2-2})+O(n^{-\re\eta_1-3})$. So the series converges absolutely and locally uniformly, and both sides of \eqref{eq:twoshift} are holomorphic on the connected domain described in the theorem. It suffices to prove the identity on a dense subset. We assume $\eta_1\eta_2p\ne0$ and $p\ne(n+\eta_1)(m+\eta_2)$ for all $n,m\ge0$.

\emph{An auxiliary function.} For $x\ne0$ let
\begin{equation}\label{eq:F}
F(x)=M\Bigl(-x-\eta_1,\,-\frac px-\eta_2\Bigr)=\frac{\Gamma(x+\eta_1)\,\Gamma(p/x+\eta_2)}{\Gamma(x+p/x+\eta_1+\eta_2+1)} .
\end{equation}
Under the present assumptions its poles are simple and lie at $x=-(n+\eta_1)$ and at $x=-p/(n+\eta_2)$, $n\ge0$. By \eqref{eq:res} and the chain rule the residues are $-R_n(t_n)$ and $pR_n(s_n)/(n+\eta_2)^2$, respectively.

\emph{Bounds on circles.} We claim that there are radii $r_k\to\infty$ and $\varrho_k\to0$ with
\begin{equation}\label{eq:circles}
\sup_{|x|=r_k}|F(x)|=O\bigl(r_k^{-\re\eta_2-1}\bigr),\qquad \sup_{|x|=\varrho_k}|F(x)|=O\bigl(\varrho_k^{\re\eta_1+1}\bigr).
\end{equation}
Put $z=x+\eta_1$ and $b=\eta_2+1+p/x$, so that $F(x)=\Gamma(p/x+\eta_2)\,\Gamma(z)/\Gamma(z+b)$. On $|x|=r$ the first factor tends to $\Gamma(\eta_2)$ and $b$ stays in a compact set. If $|\arg z|\le\pi-\delta$, \eqref{eq:gratio} gives $\Gamma(z)/\Gamma(z+b)=O(r^{-\re\eta_2-1})$. In the remaining sector we use the reflection formula,
\[
\frac{\Gamma(z)}{\Gamma(z+b)}=\frac{\sin\pi(z+b)}{\sin\pi z}\cdot\frac{\Gamma(1-z-b)}{\Gamma(1-z)} ,
\]
where $1-z$ now lies in a sector around the positive axis, so the gamma quotient is again $O(r^{-\re\eta_2-1})$. Choose $r_k=k+\re\eta_1+\tfrac12$. Since $|n+\eta_1|=n+\re\eta_1+O(1/n)$, the circle $|x|=r_k$ stays at distance at least $\tfrac14$ from every point $-(n+\eta_1)$ once $k$ is large, and these are the only zeros of $\sin\pi z$ in the sector. Hence $|\sin\pi z|\ge c\,e^{\pi|\im z|}$ there, while $|\sin\pi(z+b)|\le C e^{\pi|\im z|}$. This proves the first bound. The function $F$ is unchanged when $(x,\eta_1,\eta_2)$ is replaced by $(p/x,\eta_2,\eta_1)$, which turns the first bound into the second with $\varrho_k=|p|/(k+\re\eta_2+\tfrac12)$.

\emph{Residue theorem.} Let $x_0$ be a point that is not a pole. For large $k$,
\[
\frac1{2\pi i}\left(\oint_{|x|=r_k}-\oint_{|x|=\varrho_k}\right)\frac{F(x)}{x-x_0}\,dx=F(x_0)+\sum_{x_*}\frac{\Res_{x=x_*}F}{x_*-x_0},
\]
where $x_*$ runs over the poles in the annulus. By \eqref{eq:circles} the outer integral is $O(r_k^{-\re\eta_2-1})$ and the inner one is $O(\varrho_k^{\re\eta_1+2})$. Both tend to zero under the hypotheses. Therefore
\begin{equation}\label{eq:Fpf}
F(x_0)=\sum_{n\ge0}\left\{-\frac{R_n(t_n)}{x_0+n+\eta_1}+\frac{p\,R_n(s_n)}{(n+\eta_2)^2\,\bigl(x_0+p/(n+\eta_2)\bigr)}\right\}.
\end{equation}

\emph{Specialization.} Take $x_0=-(s+\eta_1)$. Then $F(x_0)=M(s,t)$ and $x_0+n+\eta_1=n-s$. Moreover $(n+\eta_2)x_0+p=(s+\eta_1)(t-n)$, whence
\[
\frac{p}{(n+\eta_2)^2\bigl(x_0+p/(n+\eta_2)\bigr)}=\frac{t+\eta_2}{(n+\eta_2)(t-n)}=\frac1{t-n}+\frac1{n+\eta_2}.
\]
This gives the terms $n\ge1$ of \eqref{eq:twoshift}. For $n=0$ we have $R_0(t_0)=\eta_1/(p-\eta_1\eta_2)$ and $R_0(s_0)=\eta_2/(p-\eta_1\eta_2)$, and the two terms add up to
\[
\frac{\eta_1/s+\eta_2/t+1}{p-\eta_1\eta_2}=\frac1{st},
\]
because $p-\eta_1\eta_2=st+\eta_2s+\eta_1t$.
\end{proof}

\subsection{A dispersion relation in one variable}

\begin{corollary}\label{cor:onevar}
Let $\eta_1=\eta_2=\eta$ with $\re\eta>-1$, $\eta\ne0$, and let $s,t\in\CC\setminus\NN$, $p=(s+\eta)(t+\eta)$. Then
\begin{equation}\label{eq:onevar}
M(s,t)=\sum_{n\ge0}\frac{w_n}{Y-\lambda_n},\qquad Y=s+t+2\eta,\qquad \lambda_n=n+\eta+\frac{p}{n+\eta},
\end{equation}
with $w_0=-1/\eta$ and $w_n=\bigl(1-p/(n+\eta)^2\bigr)R_n\bigl(p/(n+\eta)-\eta\bigr)$ for $n\ge1$.
\end{corollary}

\begin{proof}
For equal shifts $s_n=t_n$, so the $n$th term of \eqref{eq:twoshift} is $R_n(t_n)$ times $(s-n)^{-1}+(t-n)^{-1}+(n+\eta)^{-1}$. Put $\nu=n+\eta$. Expanding the products gives, for all $n\ge0$,
\[
(s-n)(t-n)+\nu\,(s+t-2n)=p-\nu^2,\qquad \nu\,(Y-\lambda_n)=-(s-n)(t-n).
\]
In particular $Y\ne\lambda_n$. Dividing the first identity by $\nu\,(s-n)(t-n)$ and using the second,
\[
\frac1{s-n}+\frac1{t-n}+\frac1{\nu}=\frac{p-\nu^2}{\nu\,(s-n)(t-n)}=\frac{1-p/\nu^2}{Y-\lambda_n}\qquad(n\ge1).
\]
The second identity with $n=0$ reads $st=-\eta\,(Y-\lambda_0)$, so that $1/(st)=w_0/(Y-\lambda_0)$.
\end{proof}

Thus on the hyperbola $(s+\eta)(t+\eta)=p$ the open amplitude is a function of $s+t$ alone. The two channel poles at level $n$ merge into one pole at $Y=\lambda_n$, and \eqref{eq:onevar} is a dispersion relation in the variable $Y$ whose residues $w_n$ depend only on $p$ and $\eta$. Section~\ref{sec:pi} uses this form with $\eta=1$.

\subsection{Sum rules}
In the next statement $p$ is a free parameter and $t_n$, $s_n$ are defined from it as in Theorem~\ref{thm:twoshift}.

\begin{corollary}\label{cor:sumrules}
Let $j\ge-1$ be an integer, $p\in\CC$, $\re\eta_2>j$, $\re\eta_1>-j-2$ and $\eta_1\notin\{-1,-2,\dots\}$. Then
\begin{equation}\label{eq:sumrule}
\sum_{n\ge1}(n+\eta_1)^jR_n(t_n)-p^{\,j+1}\sum_{n\ge1}\frac{R_n(s_n)}{(n+\eta_2)^{j+2}}=\frac1{\eta_2}\sum_{l=0}^{j}\Bigl(\frac p{\eta_2}\Bigr)^{j-l}\eta_1^{\,l},
\end{equation}
where the right side is zero for $j=-1$. Both series converge absolutely.
\end{corollary}

\begin{proof}
The two series converge absolutely and locally uniformly in all parameters, by the estimates in the proof of Theorem~\ref{thm:twoshift}. So it suffices to treat the generic parameters of that proof. The bounds \eqref{eq:circles} were derived there without any condition on the real parts of the shifts; they only use that $\eta_1$ and $\eta_2$ are not integers $\le0$. Integrate $x^jF(x)$ over the circles of \eqref{eq:circles}. The outer integral is $O(r_k^{\,j-\re\eta_2})$ and the inner one is $O(\varrho_k^{\,j+\re\eta_1+2})$, so both vanish in the limit and the sum of all residues of $x^jF(x)$ is zero:
\[
\sum_{n\ge0}(n+\eta_1)^jR_n(t_n)=p^{\,j+1}\sum_{n\ge0}\frac{R_n(s_n)}{(n+\eta_2)^{j+2}}.
\]
The terms with $n=0$ are $\eta_1^{\,j+1}/(p-\eta_1\eta_2)$ and $(p/\eta_2)^{j+1}/(p-\eta_1\eta_2)$. Moving them to the right and dividing the difference of powers by $p/\eta_2-\eta_1$ gives \eqref{eq:sumrule}.
\end{proof}

\begin{remark}\label{rem:superconv}
For equal shifts, $\nu^j-p^{\,j+1}\nu^{-j-2}=(1-p/\nu^2)\sum_{l\le j}\nu^l(p/\nu)^{j-l}$. Hence, for an integer $0\le i<\re\eta$, the relations \eqref{eq:sumrule} with $j=0,\dots,i$ are together equivalent to
\[
\sum_{n\ge0}w_n\lambda_n^{\,l}=0\qquad(l=0,\dots,i)
\]
in the notation of Corollary~\ref{cor:onevar}, because $\sum_{l\le j}\nu^l(p/\nu)^{j-l}$ is a monic polynomial of degree $j$ in $\lambda_n=\nu+p/\nu$. These are the superconvergence relations of the dispersion relation \eqref{eq:onevar}: along the hyperbola the amplitude decays like $|Y|^{-\re\eta-1}$. The simplest one is $\sum_{n\ge1}w_n=1/\eta$. A truncated or modified set of residues can be tested against these exact relations.
\end{remark}

\subsection{Truncation at fixed shifts}

\begin{theorem}\label{thm:fixed}
Let $M_N$ be the sum of \eqref{eq:twoshift} through $n=N$. For fixed shifts satisfying the hypotheses of Theorem~\ref{thm:twoshift}, and uniformly for $(s,t)$ in compact subsets of $(\CC\setminus\NN)^2$,
\begin{equation}\label{eq:fixed}
\begin{aligned}
M-M_N={}&-\frac{N^{-\eta_2-1}}{(\eta_2+1)\,\Gamma(1-\eta_2)}-\frac{(t+\eta_2)\,N^{-\eta_1-2}}{(\eta_1+2)\,\Gamma(1-\eta_1)}\\
&+O\bigl(N^{-\re\eta_2-2}\log N\bigr)+O\bigl(N^{-\re\eta_1-3}\log N\bigr).
\end{aligned}
\end{equation}
If $\eta_1=m_1$ and $\eta_2=m_2$ are positive integers, the displayed terms vanish and
\begin{equation}\label{eq:fixedint}
\begin{aligned}
M-M_N={}&\frac{(-1)^{m_2}(m_2-1)!\,p}{m_2+2}\,N^{-m_2-2}+\frac{(-1)^{m_1}(m_1-1)!\,p\,(t+m_2)}{m_1+3}\,N^{-m_1-3}\\
&+O\bigl(N^{-m_2-3}\log N\bigr)+O\bigl(N^{-m_1-4}\log N\bigr).
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Let $\delta_n=p/(n+\eta_1)$. By \eqref{eq:gratio}, $\Gamma(n+t_n)/\Gamma(n+1)=n^{-\eta_2-1}\,n^{\delta_n}(1+O(1/n))=n^{-\eta_2-1}(1+O(n^{-1}\log n))$, and $1/\Gamma(1-\eta_2+\delta_n)=1/\Gamma(1-\eta_2)+O(1/n)$. Hence $R_n(t_n)=n^{-\eta_2-1}/\Gamma(1-\eta_2)+O(n^{-\re\eta_2-2}\log n)$, and similarly for $R_n(s_n)$. Multiply by $(s-n)^{-1}=-n^{-1}+O(n^{-2})$ and by $(t+\eta_2)/((t-n)(n+\eta_2))=-(t+\eta_2)n^{-2}+O(n^{-3})$, and sum with $\sum_{n>N}n^{-a}=N^{1-a}/(a-1)+O(N^{-\re a})$. This gives \eqref{eq:fixed}. If $\eta_2=m$ is a positive integer, then $1/\Gamma(1-m+\delta)=(-1)^{m-1}(m-1)!\,\delta+O(\delta^2)$, so $R_n(t_n)=(-1)^{m-1}(m-1)!\,p\,n^{-m-2}+O(n^{-m-3}\log n)$. The same summation gives \eqref{eq:fixedint}.
\end{proof}

For $\eta_1=\eta_2=1$ the error is $-(s+1)(t+1)/(3N^3)+O(N^{-4}\log N)$. Larger fixed shifts improve the power, but the constants grow with the shift, and the expansions in the proof require $|p|/N$ to be small, where $p$ is of the order of the square of the shift. The next theorem shows what happens when the shift is allowed to grow with $N$.

\subsection{Shift proportional to the cutoff}

\begin{theorem}\label{thm:propshift}
Fix $\kappa>0$ and put $v=\kappa/(1+\kappa)$. For $N\ge1$ let $M_N$ be the sum of \eqref{eq:twoshift} through $n=N$ with $\eta_1=\eta_2=\kappa N$. Then, uniformly for $(s,t)$ in compact subsets of $(\CC\setminus\NN)^2$,
\begin{equation}\label{eq:propshift}
M(s,t)-M_N(s,t)=\rho(v)^N\,N^{-5/2}\,\bigl(\Lambda_N+o(1)\bigr)\qquad(N\to\infty),
\end{equation}
where
\begin{equation}\label{eq:Lambda}
\Lambda_N=-(1+2\kappa)\sqrt{\frac{2}{\pi\kappa}}\;\kappa^{-v(s+t)}\sum_{j\ge1}\theta^{\,j}\sin\bigl(\pi v(N-s-t)+\pi v^2j\bigr),\qquad \theta=(1-v)^{1-v^2}\,v^{v^2}.
\end{equation}
The sequence $\Lambda_N$ is bounded and does not tend to zero. Hence $\limsup_N|M-M_N|^{1/N}=\rho(v)$. This rate is smallest exactly for $\kappa=1$. In that case $\rho=\tfrac12$ and
\begin{equation}\label{eq:Lambda1}
\Lambda_N=-\frac{3\sqrt2}{\sqrt\pi\,(5-2\sqrt2)}\Bigl((\sqrt2-1)\sin\varphi_N+\sqrt2\cos\varphi_N\Bigr),\qquad \varphi_N=\frac\pi2\,(N-s-t).
\end{equation}
\end{theorem}

\begin{proof}
The error is the tail of the series beyond level $N$. We approximate the normalized term at each fixed offset $j$ and then use a uniform tail bound to sum these approximations.

Write $\eta=\kappa N$, $u=1-v$, $\sigma=s+t$ and $c=\eta\sigma+st$, so that $p=\eta^2+c$. For $n\ge1$ put
\[
a_n=\frac{n^2+c}{n+\eta},\qquad b_n=\frac{\eta n-c}{n+\eta},\qquad a_n+b_n=n .
\]
Since $1+t_n=1-\eta+p/(n+\eta)=1-b_n$, the definition \eqref{eq:Rn} and the reflection formula give
\begin{equation}\label{eq:Rab}
R_n(t_n)=\frac{\Gamma(n-b_n)}{\Gamma(1-b_n)\,n!}=\frac{\Gamma(a_n)\Gamma(b_n)}{\Gamma(n)}\cdot\frac{\sin\pi b_n}{\pi n}.
\end{equation}
Let $T_n=R_n(t_n)\,k_n$ with $k_n=(s-n)^{-1}+(t-n)^{-1}+(n+\eta)^{-1}$ be the $n$th term of \eqref{eq:twoshift}. Then $M-M_N=\sum_{j\ge1}T_{N+j}$. We take $N$ so large that $\re a_n>0$ and $\re b_n>0$ for all $n>N$ and all $(s,t)$ in the given compact set; the bounds below justify this choice uniformly on the given compact set.

\emph{Fixed offset.} For $n=N+j$ a direct expansion gives
\[
a_n=uN+(1-v^2)j+v\sigma+O(N^{-1}),\qquad b_n=vN+v^2j-v\sigma+O(N^{-1}),
\]
and $k_n=-(1+2\kappa)\,((1+\kappa)N)^{-1}\,(1+O(N^{-1}))$.
Stirling's formula $\log\Gamma(z)=(z-\tfrac12)\log z-z+\tfrac12\log2\pi+O(|z|^{-1})$ shows that, for $a=uN+O(1)$ and $b=vN+O(1)$ with $a+b=n$,
\[
\frac{\Gamma(a)\Gamma(b)}{\Gamma(n)}=\sqrt{\frac{2\pi}{N}}\;u^{a-1/2}\,v^{b-1/2}\,\bigl(1+O(N^{-1})\bigr).
\]
Indeed, the left side equals $\sqrt{2\pi/n}\,(a/n)^{a-1/2}(b/n)^{b-1/2}$ up to a factor $1+O(N^{-1})$. With $a=un+\alpha$ and $b=vn-\alpha$, where $\alpha=O(1)$, the two powers are $u^{a-1/2}e^{\alpha}$ and $v^{b-1/2}e^{-\alpha}$ up to factors $1+O(N^{-1})$, and the exponentials cancel.
Here $u^{a_n-1/2}v^{b_n-1/2}=\rho(v)^N\,\theta^{\,j}\,\kappa^{-v\sigma}\,(uv)^{-1/2}(1+O(N^{-1}))$ and $(uv)^{-1/2}=(1+\kappa)/\sqrt\kappa$. Inserting this in \eqref{eq:Rab} we obtain, for each fixed $j$,
\begin{equation}\label{eq:Tj}
T_{N+j}=\rho(v)^N N^{-5/2}\bigl(L_j+O(N^{-1})\bigr),\qquad L_j=-(1+2\kappa)\sqrt{\frac{2}{\pi\kappa}}\,\kappa^{-v\sigma}\,\theta^{\,j}\sin\bigl(\pi v(N-\sigma)+\pi v^2j\bigr).
\end{equation}

\emph{Uniform tail bound.} Let $c_0=|\sigma|+|st|$. For $n\ge N$ we have $|c|/(n+\eta)\le c_0$. Write $A_n=\re a_n$ and $B_n=\re b_n$. From the identities
\[
\frac{n^2}{n+\eta}-uN=\frac{j\,\bigl((1+v)N+j\bigr)}{(1+\kappa)N+j},\qquad \frac{\eta n}{n+\eta}-vN=\frac{\kappa v\,Nj}{(1+\kappa)N+j}\qquad(n=N+j)
\]
we get, with $\delta=\min\bigl(1-v^2,\ \kappa v/(2+\kappa)\bigr)>0$,
\[
A_n-uN\ge\delta j-c_0,\qquad B_n-vN\ge\delta\min(j,N)-c_0 .
\]
Fix an integer $m$ with $um\ge c_0+1$ and $vm\ge c_0+1$, and let $N'=N-m$. Then $P=A_n-uN'-1$ and $Q=B_n-vN'-1$ are at least $\delta\min(j,N)$. Since $|\Gamma(a_n)\Gamma(b_n)|\le\Gamma(A_n)\Gamma(B_n)$ and $A_n+B_n=n$,
\[
\frac{|\Gamma(a_n)\Gamma(b_n)|}{\Gamma(n)}\le\int_0^1x^{A_n-1}(1-x)^{B_n-1}dx\le\sup_{0<x<1}x^{P}(1-x)^{Q}\cdot\int_0^1\bigl(x^u(1-x)^v\bigr)^{N'}dx .
\]
The integral equals $\Gamma(uN'+1)\Gamma(vN'+1)/\Gamma(N'+2)=O(\rho(v)^NN^{-1/2})$. The supremum equals $P^PQ^Q/(P+Q)^{P+Q}$, and $\log(1+y)\ge y/(1+y)$ shows that it is at most $e^{-2PQ/(P+Q)}\le e^{-\min(P,Q)}$. Finally $|\sin\pi b_n|\le\cosh(\pi c_0)$ and $|k_n|\le C/n$. Therefore
\[
|T_{N+j}|\le C\,\rho(v)^N\,N^{-1/2}\,(N+j)^{-2}\,e^{-\delta\min(j,N)} .
\]
For $j\le N$ this is at most $C\rho(v)^NN^{-5/2}e^{-\delta j}$, and $\sum_{j>N}|T_{N+j}|\le C\rho(v)^NN^{-3/2}e^{-\delta N}$.

\emph{Summing the approximation.} Divide $T_{N+j}$ by $\rho(v)^N N^{-5/2}$. For each fixed $j$, the difference between this normalized term and $L_j$ tends to zero uniformly on compact sets by \eqref{eq:Tj}, even though $L_j$ depends on $N$. For $j\le N$ these differences are bounded by $C(e^{-\delta j}+\theta^j)$. For $j>N$ the sum of the absolute values of the normalized terms is $O(Ne^{-\delta N})$, and $\sum_{j>N}|L_j|=O(\theta^N)$. Thus the sum of the differences tends to zero uniformly, by dominated convergence for the terms with $j\le N$ and these bounds for the rest. This gives \eqref{eq:propshift} with $\Lambda_N=\sum_{j\ge1}L_j$.

\emph{The oscillatory factor.} Let $Z=\sum_{j\ge1}\theta^{\,j}e^{i\pi v^2j}\ne0$ and $\vartheta_N=\pi v(N-\sigma)$. Then $\sum_j\theta^{\,j}\sin(\vartheta_N+\pi v^2j)=(e^{i\vartheta_N}Z-e^{-i\vartheta_N}\overline Z)/(2i)$, which is bounded. If $\im\sigma\ne0$ the two terms have different moduli, so the expression is bounded away from zero. If $\im\sigma=0$ it equals $|Z|\sin(\vartheta_N+\arg Z)$, and the identity for $\sin((\vartheta_{N+1}+\arg Z)-(\vartheta_N+\arg Z))$ shows that the larger of the absolute values of two consecutive sine factors is at least $\tfrac12\sin(\pi v)>0$. This proves the statements on $\Lambda_N$ and on the upper limit. By \eqref{eq:rho}, $\rho(v)\ge\tfrac12$ with equality only for $v=\tfrac12$, that is $\kappa=1$. In that case $\theta=\tfrac12$ and $Z=(\sqrt2-1+i\sqrt2)/(5-2\sqrt2)$, which gives \eqref{eq:Lambda1}.
\end{proof}

\begin{example}\label{ex:trunc}
At $s=t=-\tfrac12$ the amplitude equals $\pi$. Table~\ref{tab:trunc} lists $\pi-M_N$ for equal shifts $\eta$. For $\eta=1$ the values follow $-1/(12N^3)$, as \eqref{eq:fixedint} predicts. For $\eta=N$ they follow \eqref{eq:propshift} and \eqref{eq:Lambda1}: at $N=40$ the leading term $2^{-N}N^{-5/2}\Lambda_N$ equals $-4.1\times10^{-17}$, and the ratio of the true error to this leading term is $1.21$, $1.11$ and $1.06$ for $N=40$, $80$ and $160$.
\begin{table}[ht]
\centering
\begin{tabular}{rccc}
\toprule
$N$ & $\eta=1$ & $\eta=5$ & $\eta=N$\\
\midrule
$10$ & $-7.6\times10^{-5}$ & $\phantom{-}5.2\times10^{-6}$ & $\phantom{-}2.2\times10^{-6}$\\
$20$ & $-1.0\times10^{-5}$ & $-8.4\times10^{-8}$ & $-3.3\times10^{-10}$\\
$40$ & $-1.3\times10^{-6}$ & $-9.7\times10^{-10}$ & $-5.0\times10^{-17}$\\
\bottomrule
\end{tabular}
\caption{The error $\pi-M_N(-\tfrac12,-\tfrac12)$ of the truncated expansion for equal shifts $\eta$.}\label{tab:trunc}
\end{table}
\end{example}

With the shift equal to the cutoff, the exponential rate is $1/2$ in the limsup sense of Theorem~\ref{thm:propshift}. This does not give a fixed ratio between consecutive errors, because $\Lambda_N$ oscillates. At $s=t=-\tfrac12$, by \eqref{eq:Lambda1}, the ratio of the errors at $N$ and $N+1$ tends to $-(2-\sqrt2)$ along the even $N$ and to $4+2\sqrt2$ along the odd $N$.

\subsection{A Mellin transform along the hyperbola}
The sum rules \eqref{eq:sumrule} are the values at integers of an identity that depends on a continuous parameter.

\begin{proposition}\label{prop:mellin}
Let $\eta_1,\eta_2,p>0$ and let $F$ be the function \eqref{eq:F}, which is positive on $(0,\infty)$. The integral $T(z)=\int_0^\infty x^{z-1}F(x)\,dx$ converges absolutely exactly in the strip $-\eta_1-1<\re z<\eta_2+1$, and there
\begin{equation}\label{eq:mellin}
\frac{\sin\pi z}{\pi}\,T(z)=Q(z)+p^z\sum_{n\ge1}\frac{R_n(s_n)}{(n+\eta_2)^{z+1}}-\sum_{n\ge1}R_n(t_n)\,(n+\eta_1)^{z-1},\qquad Q(z)=\frac{(p/\eta_2)^z-\eta_1^{\,z}}{p-\eta_1\eta_2},
\end{equation}
with $Q(z)=z\eta_1^{\,z-1}/\eta_2$ if $p=\eta_1\eta_2$. At every integer $m$ of the strip the right side vanishes. For $m\ge0$ this is \eqref{eq:sumrule} with $j=m-1$, and for $m<0$ it is the same identity for the residues of $x^{m-1}F(x)$. Moreover $(-1)^mT(m)$ equals the derivative of the right side at $z=m$:
\begin{equation}\label{eq:logsum}
(-1)^mT(m)=Q'(m)+p^m\sum_{n\ge1}\frac{R_n(s_n)}{(n+\eta_2)^{m+1}}\log\frac{p}{n+\eta_2}-\sum_{n\ge1}R_n(t_n)\,(n+\eta_1)^{m-1}\log(n+\eta_1).
\end{equation}
Since $T(m)>0$, the right side of \eqref{eq:logsum} has the sign $(-1)^m$.
\end{proposition}

\begin{proof}
By \eqref{eq:gratio}, $F(x)\sim\Gamma(\eta_2)x^{-\eta_2-1}$ as $x\to\infty$ and $F(x)\sim\Gamma(\eta_1)p^{-\eta_1-1}x^{\eta_1+1}$ as $x\to0$, with positive constants. This gives the strip, and $T$ is holomorphic there. Let first $p\ne(n+\eta_1)(m+\eta_2)$ for all $n,m\ge0$ and $0<\re z<1$. Insert the partial fractions \eqref{eq:Fpf} and use $\int_0^\infty x^{z-1}(x+c)^{-1}dx=\pi c^{z-1}/\sin\pi z$ for $c>0$. Termwise integration is justified, because the same formula with $\re z$ in place of $z$ bounds the integrals of the absolute values by two convergent series. The terms with $n=0$ combine to $Q(z)$. The two series in \eqref{eq:mellin} have terms of orders $n^{-\eta_1-\re z-2}$ and $n^{-\eta_2+\re z-2}$, so they converge locally uniformly on the whole strip, and \eqref{eq:mellin} extends to it by analytic continuation. Both sides are continuous in $p>0$, which removes the restriction on $p$. At an integer $m$ of the strip $T(m)$ is finite and $\sin\pi m=0$, so the right side vanishes, and $\sin\pi z=(-1)^m\pi(z-m)+O((z-m)^3)$ gives \eqref{eq:logsum}.
\end{proof}

The substitution $x\mapsto p/x$ gives the reflection $p^{-z/2}T_{\eta_1,\eta_2}(z)=p^{z/2}T_{\eta_2,\eta_1}(-z)$, where the subscripts show the order of the shifts.

\section{Recovering the curve from the residues}\label{sec:curve}

\subsection{Poles of the Dirichlet series}
Let $m=1$ for open and $m=2$ for closed residues. Fix $\tau\in\CC$ and suppose that for all large $n$
\[
t_n=\tau+f(1/n),\qquad f \text{ analytic near } 0,\quad f(0)=0 ,
\]
while finitely many $t_n$ are arbitrary. Dividing by the Regge behaviour \eqref{eq:Rasym} of the residues, we form
\begin{equation}\label{eq:D}
D(z)=\sum_{n\ge1}\bigl(n^{1-\tau}R_n(t_n)\bigr)^m\,n^{-z}.
\end{equation}
The problem is to recover $f$ from $D$.

\begin{theorem}\label{thm:poles}
The series \eqref{eq:D} converges absolutely for $\re z>1$ and extends to a meromorphic function on $\CC$ whose poles lie in $\{1,0,-1,-2,\dots\}$. Let $a_{k,j}$ be the coefficient of $(z-1+k)^{-j-1}$ in its Laurent expansion at $z=1-k$, and let $H_j(x)=\sum_{k\ge0}a_{k,j}x^k$. Then, as formal power series,
\begin{equation}\label{eq:Aj}
H_j(x)=H_0(x)\,\bigl(m f(x)\bigr)^j\qquad(j\ge0).
\end{equation}
In particular the pole at $z=1-k$ has order at most $k+1$. Moreover:
\begin{enumerate}
\item[(a)] If $\tau\notin\{-1,-2,\dots\}$, then $H_0(0)=\Gamma(1+\tau)^{-m}\ne0$.
\item[(b)] If $\tau=-r$ with an integer $r\ge1$ and $f(x)=c_dx^d+O(x^{d+1})$ with $c_d\ne0$, then $H_0(x)=\bigl((-1)^{r-1}(r-1)!\,c_d\bigr)^mx^{md}+O(x^{md+1})$.
\item[(c)] If $\tau=-r$ and $f=0$, then $D$ is entire.
\end{enumerate}
In cases \textup{(a)} and \textup{(b)}, $f=H_1/(mH_0)$. So the Laurent coefficients $a_{k,0}$ and $a_{k,1}$, $k\ge0$, determine the Taylor series of $f$, and then all other coefficients $a_{k,j}=[x^k]\,H_0(mf)^j$. If moreover $f(x)=c_dx^d+O(x^{d+1})$ with $c_d\ne0$, and $k_0$ is the order of $H_0$ at $x=0$, so that $k_0=0$ in case \textup{(a)} and $k_0=md$ in case \textup{(b)}, then $a_{k,j}=0$ for $k<k_0+jd$ and $a_{k_0+jd,j}\ne0$. Thus the pole at $z=1-k_0-jd$ has exact order $j+1$.
\end{theorem}

\begin{proof}
Put $x=1/n$ and $L=\log n$. For every $K$ there are polynomials $u_i$ with $u_0=1$ and $u_1(t)=t(t-1)/2$ such that
\[
\frac{\Gamma(n+t)}{\Gamma(n+1)\,n^{t-1}}=\sum_{i<K}u_i(t)\,n^{-i}+O(n^{-K})
\]
uniformly for $t$ in compact sets \cite{TricomiErdelyi}, \cite[5.11.13]{DLMF}. Since $R_n(t)=\Gamma(n+t)/(\Gamma(1+t)\,n!)$,
\[
n^{1-\tau}R_n(t_n)=e^{Lf(x)}\cdot\frac{1}{\Gamma(1+\tau+f(x))}\sum_{i<K}u_i(\tau+f(x))\,x^i+O\bigl(n^{-K}\bigr).
\]
Let $H_0(x)$ be the formal power series of $\bigl(\Gamma(1+\tau+f(x))^{-1}\sum_iu_i(\tau+f(x))x^i\bigr)^m$. Because $Lf(x)=O(L/n)$, expanding the exponential gives, for every $K$,
\[
\bigl(n^{1-\tau}R_n(t_n)\bigr)^m=\sum_{k<K}\sum_{j\le k}b_{k,j}\,\frac{L^j}{j!}\,n^{-k}+O\bigl(n^{-K}(1+L)^K\bigr),\qquad b_{k,j}=[x^k]\,H_0(x)\bigl(mf(x)\bigr)^j .
\]
Now $\sum_{n\ge1}L^jn^{-z-k}=(-1)^j\zeta^{(j)}(z+k)$, and the only singularity of this function is at $z=1-k$, with principal part $j!\,(z-1+k)^{-j-1}$. So $D(z)$ minus the corresponding finite combination of derivatives of zeta functions is a Dirichlet series with coefficients $O(n^{-K}(1+L)^K)$, holomorphic for $\re z>1-K$. The finitely many levels with arbitrary $t_n$ change $D$ by an entire function. This proves the continuation, the location of the poles, $a_{k,j}=b_{k,j}$ and hence \eqref{eq:Aj}. Statement (a) is $H_0(0)=\Gamma(1+\tau)^{-m}$. For (b) use $1/\Gamma(1-r+\epsilon)=(-1)^{r-1}(r-1)!\,\epsilon+O(\epsilon^2)$. In case (c), $R_n(-r)=0$ for $n>r$. The formula for $f$ is formal division in \eqref{eq:Aj}, and the statement on the orders holds because $H_0\,(mf)^j$ has order $k_0+jd$ at $x=0$.
\end{proof}

\begin{corollary}[hyperbola]\label{cor:hyperbola}
Let $t_n=\tau+p/(n+\eta)$ with $p\ne0$ and $\eta\notin\{-1,-2,\dots\}$.
\begin{enumerate}
\item[(a)] Let $\tau\notin\{-1,-2,\dots\}$ and $\widehat D=\Gamma(1+\tau)^mD$. Then $\widehat D$ has residue $1$ at $z=1$, and at $z=1-k$ a pole of exact order $k+1$ with leading coefficient $(mp)^k$. If
\[
\widehat D(z)=\frac{A}{z^2}+\frac Bz+O(1)\quad(z\to0),\qquad \widehat D(z)=\frac{A^2}{(z+1)^3}+\frac{C}{(z+1)^2}+O\bigl((z+1)^{-1}\bigr)\quad(z\to-1),
\]
then
\begin{equation}\label{eq:ABC}
A=mp,\qquad B=m\Bigl(\frac{\tau(\tau-1)}2-p\,\psi(1+\tau)\Bigr),\qquad C=A(B-\eta),
\end{equation}
so that $p=A/m$ and $\eta=B-C/A$.
\item[(b)] Let $\tau=-r$ with an integer $r\ge1$ and $e_r=(-1)^{r-1}(r-1)!$. Then the rightmost pole of $D$ is at $z=1-m$. It is simple with residue $(e_rp)^m$, and at $z=1-m-k$ there is a pole of exact order $k+1$ with leading coefficient $(e_rp)^m(mp)^k$.
\end{enumerate}
\end{corollary}

\begin{proof}
Here $f(x)=px/(1+\eta x)=px-p\eta x^2+\dots$. In case (a) the series $\Gamma(1+\tau)^mH_0$ starts as $1+Bx$ with $B$ as in \eqref{eq:ABC}, by $u_1(\tau)=\tau(\tau-1)/2$ and $(1/\Gamma)'=-\psi/\Gamma$. Then \eqref{eq:Aj} gives $\Gamma(1+\tau)^mH_1=Ax+A(B-\eta)x^2+\dots$ and $\Gamma(1+\tau)^mH_k=(mp)^kx^k+\dots$. Case (b) is Theorem~\ref{thm:poles}(b) with $d=1$, $c_1=p$.
\end{proof}

If $\tau$ is not known in advance, it can be found first: for $\tau\notin\{-1,-2,\dots\}$ the rightmost pole of $\sum_nR_n(t_n)^mn^{-z}$ is at $z=1+m(\tau-1)$.

\begin{corollary}[theta series]\label{cor:theta}
In the situation of Corollary~\ref{cor:hyperbola}\textup{(a)}, also for $p=0$, let
\[
\Theta(x)=1+2\sum_{n\ge1}\bigl(\Gamma(1+\tau)\,n^{1-\tau}R_n(t_n)\bigr)^me^{-\pi n^2x}\qquad(x>0).
\]
Then, with $A$, $B$ from \eqref{eq:ABC}, as $x\downarrow0$,
\begin{equation}\label{eq:theta}
\Theta(x)=x^{-1/2}+\frac A4\log^2(\pi x)+\Bigl(\frac{\gamma A}2-B\Bigr)\log(\pi x)+O(1).
\end{equation}
\end{corollary}

\begin{proof}
For $c>\tfrac12$ and $y=\pi x$, Mellin inversion gives $\Theta(x)-1=\frac1{2\pi i}\int_{c-i\infty}^{c+i\infty}2\Gamma(u)\widehat D(2u)\,y^{-u}du$. By the proof of Theorem~\ref{thm:poles} with $K=2$, $\widehat D(2u)$ is a finite combination of derivatives of zeta functions plus a bounded holomorphic function on $\re u\ge-\epsilon$, for any $0<\epsilon<\tfrac12$. It therefore grows at most polynomially on vertical lines, while $\Gamma(u)$ decays exponentially. Shift the line to $\re u=-\epsilon$; the new integral is $O(y^{\epsilon})$ \cite{FGD}. The pole at $u=\tfrac12$ contributes $\sqrt\pi\,y^{-1/2}=x^{-1/2}$. At $u=0$,
\[
2\Gamma(u)\widehat D(2u)=\frac{A}{2u^3}+\frac{B-\gamma A/2}{u^2}+O(u^{-1}),
\]
and multiplication by $y^{-u}$ gives the residue $\tfrac14A\log^2y+(\tfrac12\gamma A-B)\log y+O(1)$.
\end{proof}

\begin{example}\label{ex:hyp}
Take $\tau=\eta=0$, the hyperbola $st=p$. The normalized residues have the product form $nR_n(p/n)=\prod_{j=1}^{n-1}(1+p/(nj))$, and $\psi(1)=-\gamma$ gives
\[
\widehat D(z)=\frac{mp}{z^2}+\frac{mp\gamma}{z}+O(1),\qquad \Theta(x)=x^{-1/2}+\frac{mp}4\log^2(\pi x)-\frac{mp\gamma}2\log(\pi x)+O(1).
\]
At $p=0$ the Dirichlet series is the Riemann zeta function and $\Theta$ is the Jacobi theta function. The double pole at $z=0$ and the squared logarithm measure the departure from fixed transfer, with a coefficient that is twice as large for the closed string.
\end{example}

\begin{remark}[limits of the reconstruction]\label{rem:limits}
Only the Taylor series of $f$ at the origin enters. Changing finitely many levels adds an entire function to $D$. So does a change that is smaller than every power of $1/n$, for instance $t_n\mapsto t_n+e^{-n}$. No finite list of poles suffices either: for $f(x)=x^d$ and $\tau\notin\{-1,-2,\dots\}$ the first pole of order two is at $z=1-d$.
\end{remark}

\subsection{Positive integer transfer}
At fixed transfer the closed-string series is
\[
\Omega(z,\tau)=\sum_{n\ge1}R_n(\tau)^2\,n^{-z},
\]
which converges for $\re z>2\re\tau-1$ and is meromorphic in $(z,\tau)\in\CC^2$. Its values at $z=-k$ are the zeta-regularized moments $\sum_nn^kR_n(\tau)^2$.

\begin{proposition}\label{prop:integer}
Let $\tau_0\ge1$ and $k\ge0$ be integers, and write $R_n(\tau_0)^2=\sum_{i=0}^{2\tau_0-2}\chi_in^i$. Then
\[
\Omega(-k,\tau_0)=\sum_{i=0}^{2\tau_0-2}\chi_i\,\zeta(-k-i),\qquad\text{whereas}\qquad\lim_{\tau\to\tau_0}\Omega(-k,\tau)=-\frac{\delta_{k,0}}{\tau_0^2}.
\]
For example $\Omega(z,1)=\zeta(z)$, so $\Omega(0,1)=-\tfrac12$, while $\Omega(0,\tau)\to-1$ as $\tau\to1$.
\end{proposition}

\begin{proof}
The first formula is immediate, since $R_n(\tau_0)=(n+1)_{\tau_0-1}/\tau_0!$ is a polynomial in $n$. For the second, let $\re\tau<(1-k)/2$ and $r_n=(\tau)_n/n!$, so that $r_0=1$ and $r_n=\tau R_n(\tau)$ for $n\ge1$. Gauss's summation theorem \cite[15.4.20]{DLMF} gives, for $0\le j\le k$,
\[
\sum_{n\ge0}n(n-1)\cdots(n-j+1)\,r_n^2=\frac{(\tau)_j^2}{j!}\,{}_2F_1(\tau+j,\tau+j;j+1;1)=(-1)^j\frac{(\tau)_j^2}{(2\tau)_j}\cdot\frac{\Gamma(1-2\tau)}{\Gamma(1-\tau)^2}.
\]
Since $n^k$ is a combination of the polynomials $n(n-1)\cdots(n-j+1)$, $j\le k$, we get $\tau^2\,\Omega(-k,\tau)=g_k(\tau)\Gamma(1-2\tau)/\Gamma(1-\tau)^2-\delta_{k,0}$ with a rational function $g_k$ that is regular at $\tau=\tau_0$. Both sides are meromorphic in $\tau$, so the identity persists near $\tau=\tau_0$. There $\Gamma(1-2\tau)$ has a simple pole and $\Gamma(1-\tau)^{-2}$ a double zero, which gives the limit.
\end{proof}

The mechanism is the following. By \eqref{eq:Rasym} and its refinements, $R_n(\tau)^2=n^{2\tau-2}\sum_id_i(\tau)n^{-i}$ with entire coefficients $d_i$, so $\Omega(z,\tau)$ has the polar terms $d_i(\tau)/(z-2\tau+1+i)$. The line with $i=2\tau_0+k-1$ passes through $(z,\tau)=(-k,\tau_0)$, and $d_i(\tau_0)=0$ there because $R_n(\tau_0)^2$ is a polynomial of degree $2\tau_0-2$ in $n$. On the line $\tau=\tau_0$ the term is absent. On the line $z=-k$ it tends to $-d_i'(\tau_0)/2$ as $\tau\to\tau_0$, and all other terms are continuous at this point. Hence
\[
\Omega(-k,\tau_0)-\lim_{\tau\to\tau_0}\Omega(-k,\tau)=\tfrac12\,d_{2\tau_0+k-1}'(\tau_0):
\]
the coefficient vanishes at the integer transfer but contributes through its derivative.

\section{Fixed momentum transfer}\label{sec:fixed}

\subsection{The dispersion relation}
Fix $\tau$ and put
\[
q_n=n+\frac\tau2,\qquad M_\tau(\nu)=M_{\cl}\Bigl(\nu-\frac\tau2,\ \tau\Bigr)=\frac{\Gamma(-\tau)}{\Gamma(1+\tau)}\cdot\frac{\Gamma(\tfrac\tau2-\nu)\,\Gamma(\tfrac\tau2+\nu)}{\Gamma(1-\tfrac\tau2+\nu)\,\Gamma(1-\tfrac\tau2-\nu)} .
\]
The third invariant is $w=-\nu-\tau/2$, so crossing $s\leftrightarrow w$ is the symmetry $M_\tau(-\nu)=M_\tau(\nu)$.

\begin{proposition}[dispersion relation]\label{prop:disp}
Let $\tau\notin\mathbb Z$ and let $J\ge0$ be an integer with $\re\tau<J+1$. For $\nu\ne\pm q_n$,
\begin{equation}\label{eq:disp}
M_\tau(\nu)=\sum_{j<J}a_j\nu^{2j}+\nu^{2J}\sum_{n\ge0}\frac{2q_n\,R_n(\tau)^2}{q_n^{2J}\,(\nu^2-q_n^2)},
\end{equation}
where $a_j$ is the coefficient of $\nu^{2j}$ in the Taylor expansion of $M_\tau$ at $\nu=0$. The series converges absolutely. If it is cut at level $N$, the error is $O(|\nu|^{2J}N^{2\re\tau-2J-2})$ locally uniformly, and the truncated expression keeps the crossing symmetry, the residues of all retained poles, and the coefficients $a_0,\dots,a_{J-1}$.
\end{proposition}

\begin{proof}
Let first $\re\tau<1$ and $J=0$. With $s=\nu-\tau/2$ and $w=-\nu-\tau/2$, the summation theorem of Rogers and Dougall for a very well poised ${}_5F_4$ \cite{Dougall}, \cite[16.4.9]{DLMF}, with parameters $(\tau;\tau,-s,-w)$, reads
\[
\sum_{n\ge0}\Bigl(\frac{(\tau)_n}{n!}\Bigr)^2\,\frac{\tau+2n}{\tau}\cdot\frac{s}{s-n}\cdot\frac{w}{w-n}=\frac{\Gamma(1-s)\Gamma(1-w)\Gamma(1-\tau)}{\Gamma(1+s)\Gamma(1+w)\Gamma(1+\tau)},
\]
and its convergence condition is $\re(1-\tau)>0$. The right side is $-sw\tau\,M_\tau(\nu)$, and $(s-n)(w-n)=q_n^2-\nu^2$. Dividing by $-sw\tau$ gives \eqref{eq:disp} with $J=0$. For $J\ge1$ insert
\[
\frac1{\nu^2-q^2}=-\sum_{j<J}\frac{\nu^{2j}}{q^{2j+2}}+\frac{\nu^{2J}}{q^{2J}(\nu^2-q^2)} .
\]
The polynomial part is identified by comparison at $\nu=0$. By \eqref{eq:Rasym} the $n$th term of the last series is $O(|\nu|^{2J}n^{2\re\tau-2J-3})$, so the series is holomorphic in $\tau$ for $\re\tau<J+1$, $\tau\notin\mathbb Z$, and the identity extends to that domain by analytic continuation. The same bound gives the truncation error. The remaining assertions hold term by term.
\end{proof}

\begin{remark}\label{rem:sc}
Let $j\ge0$ be an integer, $\tau\notin\mathbb Z$ and $\re\tau<-j$. On the imaginary axis $M_\tau(\nu)=O(|\nu|^{2\re\tau-2})$ by \eqref{eq:gratio}. Expanding $1/(\nu^2-q_n^2)$ in powers of $\nu^{-2}$ in \eqref{eq:disp} with $J=0$ and letting $\nu\to i\infty$ gives, by induction on $i$, the superconvergence relations $\sum_{n\ge0}q_n^{2i+1}R_n(\tau)^2=0$ for $0\le i\le j$. By continuity in $\tau$ they also hold at the integers $\tau<-j$.
\end{remark}

\subsection{Bounds for the levels above a cutoff}
Let $\tau<1$ be real and not a negative integer, let $N\ge0$ be an integer with $q_{N+1}>0$, and write $x=\nu^2$. For $-2<\tau<1$ every $N\ge0$ is allowed. For $n>N$ put
\[
g_n=\frac{2R_n(\tau)^2}{q_n},\qquad \xi_n=\frac1{q_n^2},\qquad \Phi_N(x)=\sum_{n>N}\frac{g_n}{1-\xi_nx}=\sum_{n>N}\frac{2q_nR_n(\tau)^2}{q_n^2-x}.
\]
The weights $g_n$ are positive, because $R_n(\tau)$ is real and nonzero and $q_n>0$, and the nodes $\xi_n$ decrease to zero. For $\tau\ne0$, by \eqref{eq:disp} with $J=0$, $-\Phi_N$ is the contribution of all levels above $N$ to the amplitude. For $\tau=0$ the series is the limit of this contribution as $\tau\to0$, the forward limit. The numbers
\[
m_0=\Phi_N(0),\qquad m_1=\Phi_N'(0)
\]
are, up to sign, their contributions to the first two coefficients of the expansion at the crossing-symmetric point $s=w=-\tau/2$. Suppose that only $m_0$, $m_1$ and the spectrum are known. Extremal problems of this kind, with a discrete support, are treated in \cite{IKLS}.

\begin{theorem}\label{thm:heavy}
Let $h=m_1/m_0$ and $b=\xi_{N+1}$. Then $0<h<b$. Choose the consecutive nodes with $\xi_{j+1}\le h\le\xi_j$, and let $\phi(\xi)=1/(1-\xi x)$. For every real $x<1/b$,
\begin{equation}\label{eq:heavy}
m_0\,\frac{(\xi_j-h)\,\phi(\xi_{j+1})+(h-\xi_{j+1})\,\phi(\xi_j)}{\xi_j-\xi_{j+1}}\ \le\ \Phi_N(x)\ \le\ m_0\Bigl(1-\frac hb+\frac hb\,\phi(b)\Bigr).
\end{equation}
Both bounds are optimal for the given data: among all nonnegative weights on the nodes $\xi_n$, $n>N$, with these two moments, the lower bound is attained and the upper bound is the supremum. For the weights $g_n$ of the string amplitude both inequalities are strict when $x\ne0$.
\end{theorem}

\begin{proof}
The weights $g_n/m_0$ sum to one and have mean $h$, so $0<h<b$. On $[0,b]$ the function $\phi$ is convex, since $1-\xi x>0$ there. Let $\ell$ be the linear function that agrees with $\phi$ at $\xi_{j+1}$ and $\xi_j$. Then
\[
\phi(\xi)-\ell(\xi)=\frac{x^2\,(\xi-\xi_{j+1})(\xi-\xi_j)}{(1-\xi x)(1-\xi_{j+1}x)(1-\xi_jx)},
\]
which is nonnegative at every node, because no node lies strictly between $\xi_{j+1}$ and $\xi_j$. Summing $\phi\ge\ell$ against the weights gives the lower bound $m_0\,\ell(h)$. The same identity for the chord through $0$ and $b$ gives $\phi\le$ chord on $[0,b]$, hence the upper bound. Weights at $\xi_{j+1},\xi_j$ with mean $h$ attain the lower bound. Weights at $b$ and at $\xi_k$ with mean $h$ approach the upper bound as $k\to\infty$. Strictness holds because every weight $g_n$ is positive.
\end{proof}

\begin{example}[forward limit]\label{ex:forward}
For $\tau=0$ we have $R_n(0)=1/n$, $q_n=n$, and
\[
\Phi_0(x)=\sum_{n\ge1}\frac{2}{n(n^2-x)}=-\frac{\psi(1+\sqrt x)+\psi(1-\sqrt x)+2\gamma}{x},\qquad m_0=2\zeta(3),\quad m_1=2\zeta(5).
\]
Here $h=\zeta(5)/\zeta(3)$ lies between $\xi_2=\tfrac14$ and $\xi_1=b=1$, and the difference of the two bounds in \eqref{eq:heavy} is
\[
\frac{2\zeta(3)\,(1-h)\,x^2}{4\,(1-x)(1-x/4)} .
\]
At $x=\tfrac14$, where $\Phi_0(\tfrac14)=16\log2-8$, the theorem gives
\[
\frac{88\,\zeta(3)+32\,\zeta(5)}{45}<16\log2-8<2\zeta(3)+\frac23\zeta(5),\qquad\text{that is}\qquad 3.08806<3.09035<3.09540 .
\]
Two coefficients thus determine the sum over all massive levels at this point to within a quarter of a percent.
\end{example}

\subsection{Near a point of level truncation}
At $t=-r$ with an integer $r\ge1$ the residues $R_n(-r)^2$ vanish to second order for $n>r$, so the sum in \eqref{eq:disp} terminates. This is the level truncation of \cite{CHR}. The next result gives the leading contribution of all levels above $r$ as the transfer moves away from $-r$.

\begin{theorem}\label{thm:leveltrunc}
Let $r\ge1$ be an integer, $\tau=-r+\epsilon$ and $x=\nu^2$. Let $\Phi_r(x)=\sum_{n>r}2q_nR_n(\tau)^2/(q_n^2-x)$, so that $-\Phi_r$ is the contribution of the levels above $r$ to \eqref{eq:disp} with $J=0$. As $\epsilon\to0$ in $\CC$,
\begin{equation}\label{eq:Gr}
\Phi_r(x)=\epsilon^2\,G_r(x)+O(|\epsilon|^3),\qquad G_r(x)=\sum_{n>r}\frac{2(n-r/2)}{(n-r/2)^2-x}\left(\frac{(r-1)!\,(n-r-1)!}{n!}\right)^2,
\end{equation}
uniformly for $x$ in compact sets away from the points $(n-r/2)^2$, $n>r$. The first pole of $G_r$ is at $x=(1+r/2)^2$, and all Taylor coefficients of $G_r$ at $x=0$ are positive.
\end{theorem}

\begin{proof}
For $n>r$ the product $(1+t)_{n-1}$ contains the factor $t+r$ exactly once, and removing it gives
\[
\frac{d}{dt}R_n(t)\Big|_{t=-r}=(-1)^{r-1}\,\frac{(r-1)!\,(n-r-1)!}{n!}.
\]
Choose $0<\delta<\tfrac12$ so small that $|q_n^2-x|$ is bounded below by a positive constant for all $|\epsilon|\le\delta$, all $n>r$ and all $x$ in the given compact set. This is possible because that set is bounded and has positive distance from the points $(n-r/2)^2$. For $|\epsilon|\le\delta$, the simple zero of $1/\Gamma(1-r+\epsilon)$ and \eqref{eq:gratio} give $|R_n(-r+\epsilon)/\epsilon|\le Cn^{-r-1+\delta}$, while $2q_n/(q_n^2-x)=O(1/n)$ on the compact set. Hence $\Phi_r(x)/\epsilon^2$ is a normally convergent series of holomorphic functions of $\epsilon$. Its value at $\epsilon=0$ is $G_r(x)$, and Cauchy's estimate gives the error term. The limiting poles of the removed levels satisfy $x\le(r/2)^2$, the remaining ones $x\ge(1+r/2)^2$, and every term of $G_r$ has positive Taylor coefficients.
\end{proof}

\begin{example}\label{ex:G1}
For $r=1$, partial fractions give, with $x=\nu^2$,
\[
G_1(x)=\sum_{n\ge2}\frac{2n-1}{n^2(n-1)^2\bigl((n-\tfrac12)^2-x\bigr)}=\frac{\psi(1)+\psi(2)-\psi(\tfrac32+\nu)-\psi(\tfrac32-\nu)-(x-\tfrac14)}{(x-\tfrac14)^2}.
\]
In particular $G_1(0)=64\log2-44$, and at the removable point $G_1(\tfrac14)=2\zeta(3)-2$. So near $t=-1$ the levels $n\ge2$ contribute $-(64\log2-44)(t+1)^2$ to the closed amplitude at $\nu=0$, to leading order.
\end{example}

\section{Fixed angle}\label{sec:angle}

\subsection{Asymptotics and the generating function}
Let $0<a<1$ and $\beta\in\CC$, and take $t=\beta-an$ at level $n$. Write
\[
c_n=R_n(\beta-an),\qquad d_n=c_n^2,\qquad \rho=\rho(a)=a^a(1-a)^{1-a},\qquad \ell=-2\log\rho .
\]

\begin{proposition}\label{prop:fa}
Uniformly for $a$ in compact subsets of $(0,1)$ and $\beta$ in compact subsets of $\CC$,
\begin{equation}\label{eq:fa}
c_n=\sqrt{\frac2\pi}\,(1-a)^{\beta-1/2}\,a^{-\beta-1/2}\,n^{-3/2}\,\rho^{\,n}\,\sin\bigl(\pi(an-\beta)\bigr)\,\bigl(1+O(n^{-1})\bigr).
\end{equation}
Moreover $\limsup|c_n|^{1/n}=\rho$ and $\limsup|d_n|^{1/n}=\rho^2$.
\end{proposition}

\begin{proof}
For large $n$ the reflection formula gives the exact identity
\begin{equation}\label{eq:cnexact}
c_n=\frac{\Gamma((1-a)n+\beta)\,\Gamma(an-\beta)}{\pi\,\Gamma(n+1)}\,\sin\bigl(\pi(an-\beta)\bigr),
\end{equation}
and Stirling's formula gives \eqref{eq:fa}. For the upper limits, the sine does not tend to zero. This is clear if $\im\beta\ne0$. If $\beta$ is real and the sine tended to zero, the distance from $an-\beta$ to the integers would tend to zero, and subtracting consecutive values would make $a$ an integer.
\end{proof}

The factor $\rho^n$ is the counterpart, for a single level, of the exponential decay of the amplitude at fixed angle \cite{GrossMende}. The same function \eqref{eq:rho} gives the rate in Theorem~\ref{thm:propshift}.

\begin{proposition}[generating function]\label{prop:gf}
Let $B(y)$ be the solution of $B=1+yB^{1-a}$ that is analytic near $y=0$ with $B(0)=1$. It extends to an analytic function without zeros on the disc $|y|<1/\rho$, and powers of $B$ are defined there by the branch of $\log B$ that vanishes at $y=0$.
\begin{enumerate}
\item[(a)] For $|y|<1/\rho$,
\[
\sum_{n\ge1}c_ny^n=\frac{B(y)^\beta-1}{\beta}\quad(\beta\ne0),\qquad \sum_{n\ge1}c_ny^n=\log B(y)\quad(\beta=0).
\]
\item[(b)] The closed-string series $\sum_nd_ny^n$ has radius of convergence $\rho^{-2}$.
\item[(c)] If $a=r/q$ with integers $0<r<q$, and $Q(v)=\bigl((1-a)v+\beta\bigr)_{q-r}\,(av-\beta)_r$, then
\[
(n+1)_q\,c_{n+q}=(-1)^rQ(n)\,c_n,\qquad (n+1)_q^{\,2}\,d_{n+q}=Q(n)^2\,d_n\qquad(n\ge1).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) With $U=B-1$ the equation is $U=y(1+U)^{1-a}$, and Lagrange inversion \cite{GKP} gives
\[
[y^n]\,\frac{(1+U)^\beta-1}{\beta}=\frac1n\,[u^{n-1}]\,(1+u)^{\beta-1+(1-a)n}=\frac{(1+\beta-an)_{n-1}}{n!}=c_n .
\]
The case $\beta=0$ follows by letting $\beta\to0$. By Proposition~\ref{prop:fa} the series converge for $|y|<1/\rho$. The series with $\beta=0$ defines an analytic function there, and its exponential continues $B$ to the whole disc, together with the functional equation and the formula for every $\beta$. (b) follows from Proposition~\ref{prop:fa}. (c) Replacing $n$ by $n+q$ in \eqref{eq:cnexact} raises the two gamma arguments by $q-r$ and $r$ and multiplies the sine by $(-1)^r$. Both sides of the recurrence are polynomials in $\beta$, so it holds for all $\beta$ and all $n\ge1$.
\end{proof}

The identity in (a) is the classical generalized binomial series \cite{GKP}. The recurrence in (c) says that at a rational angle the residues at levels $n$ and $n+q$ differ by an explicit rational factor. Equivalently, $\sum_nd_ny^n$ is annihilated up to the single term $(q!)^2d_qy^q$ by the operator $(\vartheta-q+1)_q^{\,2}-y^qQ(\vartheta)^2$, $\vartheta=y\,d/dy$.

\begin{example}\label{ex:half}
For $a=\tfrac12$ and $\beta=0$ we get $B(y)=\bigl(\tfrac12(y+\sqrt{y^2+4})\bigr)^2$ and $\sum_nc_ny^n=2\operatorname{arsinh}(y/2)$. The even residues vanish, $c_{2k+1}=(-1)^k(\tfrac12)_k^2/(2k+1)!$, and
\[
\sum_{n\ge1}d_ny^n=y\;{}_4F_3\Bigl(\tfrac12,\tfrac12,\tfrac12,\tfrac12;\,1,\tfrac32,\tfrac32;\,\frac{y^2}{16}\Bigr).
\]
For every $0<a<1$ and $\beta=0$, the point $y=e^{i\pi(1+a)/3}$ is the end of the path $y=2i\sin(\alpha/2)e^{i(a-1/2)\alpha}$, $0\le\alpha\le\pi/3$, which stays in $|y|\le1<1/\rho$. Along it $B=e^{i\alpha}$ and $\log B=i\alpha$: this function satisfies the equation, it starts at $B=1$, and the derivative $a+(1-a)e^{-i\alpha}$ of $B-1-yB^{1-a}$ with respect to $B$ does not vanish on the path, so the solution is locally unique. Taking the imaginary part of $\log B=i\pi/3$ at the end point gives
\[
\pi=3\sum_{n\ge1}R_n(-an)\,\sin\frac{(1+a)n\pi}{3}\qquad(0<a<1),
\]
with terms of order $n^{-3/2}\rho(a)^n$. At $a=\tfrac12$ this is Newton's arcsine series, and it is also the fastest member of the family.
\end{example}

\subsection{Range of validity of the Regge behaviour}
At level $n$ let $t$ be real with $-n<t\le0$. For massless external states $-t/n=\sin^2(\phi/2)$, where $\phi$ is the scattering angle. Write
\[
R_n(t)=\frac{n^{t-1}}{\Gamma(1+t)}\,E_n(t),\qquad E_n(t)=\frac{n^{1-t}\,\Gamma(n+t)}{\Gamma(n+1)},
\]
so that $E_n(t)$ is the factor by which the residue differs from its Regge behaviour \eqref{eq:Rasym}.

\begin{proposition}\label{prop:range}
Let $-n<t\le0$ and $\epsilon=|t|/n$. Then
\begin{equation}\label{eq:range}
0\ \le\ \log E_n(t)-\Bigl(n\bigl((1-\epsilon)\log(1-\epsilon)+\epsilon\bigr)-\tfrac12\log(1-\epsilon)\Bigr)\ \le\ \frac{|t|}{12\,n\,(n-|t|)} .
\end{equation}
Consequently $E_n(t)\to1$ if and only if $t=o(\sqrt n)$. If $|t|/\sqrt n\to c$ then $E_n(t)\to e^{c^2/2}$, and the corresponding factor $E_n(t)^2$ for the closed string tends to $e^{c^2}$. If $|t|\to\infty$ with $t=o(n)$ then $\log E_n(t)\sim t^2/(2n)$.
\end{proposition}

\begin{proof}
Write $\log\Gamma(y)=(y-\tfrac12)\log y-y+\tfrac12\log2\pi+r(y)$ for $y>0$. Binet's formula \cite[5.9.10]{DLMF} gives $r(y)=2\int_0^\infty\arctan(u/y)\,(e^{2\pi u}-1)^{-1}du$, hence $0<-r'(y)<1/(12y^2)$, because $\int_0^\infty u\,(e^{2\pi u}-1)^{-1}du=\tfrac1{24}$. A direct substitution shows that the middle expression in \eqref{eq:range} equals $r(n-|t|)-r(n)$, and integrating the bound for $r'$ proves \eqref{eq:range}. The bracket in \eqref{eq:range} is at least $t^2/(2n)$, and for $|t|\le n/2$ it equals $t^2/(2n)+O(|t|^3/n^2+|t|/n)$. This gives the three limits.
\end{proof}

The Regge behaviour is therefore a good approximation to the level-$n$ residue exactly when $|t|\ll\sqrt n$, that is for angles $\phi\ll n^{-1/4}$. For instance $E_{100}(-10)=1.769$: at level $100$ and $t=-10$ the Regge approximation is off by $77$ percent.

\subsection{Determining the angle from moments}
For the rest of this section $\beta$ is real, so that $d_n\ge0$. Let
\[
\mu_k=\sum_{n\ge1}n^{2k}\,d_n .
\]

\begin{theorem}\label{thm:angle}
Define
\[
C=\frac{(1-a)^{2\beta-1}\,a^{-2\beta-1}}{\pi},\qquad b=\frac{\beta^2-\beta+\tfrac16}{1-a}+\frac{\beta^2+\beta+\tfrac16}{a}-\frac16 .
\]
As $k\to\infty$ through the integers,
\begin{equation}\label{eq:moments}
\mu_k=\frac{C\,\Gamma(2k-2)}{\ell^{\,2k-2}}\left(1+\frac{b\,\ell}{2k-3}+O(k^{-2})\right).
\end{equation}
Consequently the moments of high order determine $(a,\beta)$ up to the exchange $(a,\beta)\leftrightarrow(1-a,-\beta)$, which leaves every $d_n$ unchanged.
\end{theorem}

\begin{proof}
In the logarithmic Stirling expansion of $\Gamma(x+y)$ the first correction is $(y^2-y+\tfrac16)/(2x)$. Squaring \eqref{eq:cnexact} therefore gives
\[
d_n=C\,e^{-\ell n}\,n^{-3}\,\bigl(1-\cos2\pi(an-\beta)\bigr)\Bigl(1+\frac bn+O(n^{-2})\Bigr).
\]
For an integer $q\ge1$ and $\re\mu>0$, differentiating the partial fractions of $\coth$ \cite[4.36.3]{DLMF} gives
\[
\sum_{n\ge1}n^q\,e^{-\mu n}=q!\sum_{j\in\mathbb Z}\frac1{(\mu+2\pi ij)^{q+1}} .
\]
For $\mu=\ell$ the term $j=0$ dominates, and the others are smaller by a factor $O(\theta^q)$ with some $0<\theta<1$. For $\mu=\ell\mp2\pi ia$ every denominator has modulus at least $\sqrt{\ell^2+4\pi^2\min(a,1-a)^2}$, so the whole sum is $O(\theta^q\,q!\,\ell^{-q-1})$. Hence the cosine contributes an exponentially small relative amount to the sums with $q=2k-3$ and $q=2k-4$, and the remainder $O(n^{-2})$ contributes $O(\Gamma(2k-4)\ell^{-(2k-4)})$. Finitely many initial levels are negligible on this scale. This proves \eqref{eq:moments}.

From \eqref{eq:moments}, $\ell=\lim(\Gamma(2k-2)/\mu_k)^{1/(2k-2)}$. The function $\ell(a)$ is symmetric about $\tfrac12$ and strictly increasing on $(0,\tfrac12]$, so $\ell$ gives $a$ up to $a\leftrightarrow1-a$. The leading coefficient gives $C$. If $a\ne\tfrac12$,
\[
\beta=\frac{\log\bigl(\pi C\,a(1-a)\bigr)}{2\log\bigl((1-a)/a\bigr)} .
\]
If $a=\tfrac12$ then $C=4/\pi$ for every $\beta$, and the next coefficient $b=4\beta^2+\tfrac12$ gives $|\beta|$. Finally $R_n(-n-t)=(-1)^{n-1}R_n(t)$, by reversing the product \eqref{eq:Rn}, so the exchange preserves every squared residue.
\end{proof}

The exchange is the crossing $t\leftrightarrow w$ at fixed $s=n$, so the ambiguity is the one that must remain. For $a=0.3$ and $\beta=0.2$, where $\ell=1.22173$, the ratio $\bigl((2k-2)(2k-1)\mu_k/\mu_{k+1}\bigr)^{1/2}$ equals $1.2278$, $1.2230$, $1.2220$ for $k=10,20,40$.

\subsection{A theta series and its Borel transform}
Let $W(x)=\sum_{n\ge1}d_n\,e^{-\pi n^2x}$ for $x\ge0$.

\begin{theorem}\label{thm:borel}
The function $W$ has the following properties.
\begin{enumerate}
\item[(a)] $W$ is infinitely differentiable from the right at $x=0$, with $W^{(k)}(0)=(-\pi)^k\mu_k$, and for all $K\ge1$ and $x\ge0$
\[
\Bigl|\,W(x)-\sum_{k<K}\frac{(-\pi x)^k}{k!}\,\mu_k\Bigr|\le C_0\Bigl(\frac{4\pi}{\ell^2}\Bigr)^K K!\,x^K ,
\]
with $C_0$ independent of $K$ and $x$. The Taylor series itself diverges for every $x\ne0$.
\item[(b)] The Borel transform $\widehat W(\omega)=\sum_{k\ge0}(-\pi)^k\mu_k\,\omega^k/(k!)^2$ has radius of convergence $\omega_0=\ell^2/(4\pi)$. It equals $\sum_{n\ge1}d_n\,J_0(2n\sqrt{\pi\omega})$ in the region $|\im\sqrt\omega|<\sqrt{\omega_0}$, and its only singularity on the circle $|\omega|=\omega_0$ is $\omega=-\omega_0$.
\item[(c)] $W(x)=\int_0^\infty e^{-u}\,\widehat W(xu)\,du$ for $x\ge0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Proposition~\ref{prop:fa}, $d_n\le C_1e^{-\ell n}$, which permits termwise differentiation on $x\ge0$. The Taylor remainder of $e^{-u}$ is at most $u^K/K!$ for $u\ge0$, so the remainder in (a) is at most
\[
\frac{C_1(\pi x)^K}{K!}\sum_{n\ge1}n^{2K}e^{-\ell n}\le\frac{C_1e^{\ell}\,(\pi x)^K\,(2K)!}{K!\;\ell^{2K+1}},
\]
and $(2K)!\le4^K(K!)^2$. Divergence follows from \eqref{eq:moments}.

(b) By \eqref{eq:moments} and Stirling's formula,
\[
[\omega^k]\,\widehat W(\omega)\sim(-1)^k\,\frac{C\,\ell^2}{8\sqrt\pi}\;\omega_0^{-k}\,k^{-7/2},
\]
so the radius is $\omega_0$. Since $|J_0(z)|\le e^{|\im z|}$ \cite[10.14.3]{DLMF} and $d_n=O(n^{-3}e^{-\ell n})$, the Bessel series converges normally for $2\sqrt\pi\,|\im\sqrt\omega|\le\ell$. Expanding $J_0$ term by term near the origin identifies it with $\widehat W$. The stated region contains every point of the circle except $-\omega_0$. The series $\widehat W(-\omega_0y)$ has nonnegative coefficients and radius of convergence one, so $y=1$ is a singular point by Pringsheim's theorem \cite[\S7.21]{Titchmarsh}.

(c) For $v\ge0$ the power series of $J_0$ may be integrated term by term, because $\sum_k(vu)^k/(k!)^2\le e^{2\sqrt{vu}}$, and this gives
\[
\int_0^\infty e^{-u}J_0(2\sqrt{vu})\,du=\sum_{k\ge0}\frac{(-v)^k}{k!}=e^{-v}.
\]
Take $v=\pi n^2x$ and sum over $n$, which is allowed since $|J_0|\le1$ on the real axis and $\sum_nd_n<\infty$.
\end{proof}

So the expansion of $W$ at $x=0$ diverges, but it is Borel summable. Indeed, by (b) the Borel transform is analytic and bounded in the region $|\im\sqrt\omega|<\sqrt{\omega_0}$, which contains all points at distance less than $\omega_0$ from the positive real axis, and by (c) its Laplace integral reproduces $W$. The singularity of the Borel transform nearest to the origin lies at $-\ell^2/(4\pi)$, where $\ell=-2\log\rho(a)$ is the exponent of the decay at fixed angle.

\section{Rational approximations to \texorpdfstring{$\pi$}{pi}}\label{sec:pi}

The open amplitude takes the value $\pi$ times a rational number at every point with two half-integer arguments, and the closed residues at half-integer transfer sum to rational multiples of $1/\pi$. This makes $\pi$ a convenient test case for the results of the preceding sections. All approximants below are rational numbers, and every bound is explicit.

\subsection{The partial fraction series with shift equal to the cutoff}
At $s=t=-\tfrac12$ the expansion \eqref{eq:twoshift} reads
\[
\pi=4+\sum_{n\ge1}\frac{1}{n!\,(2n+1)}\left\{\frac{1-2\eta_2}{n+\eta_2}\,\Bigl(1-\eta_1+\frac{p}{n+\eta_2}\Bigr)_{n-1}-2\,\Bigl(1-\eta_2+\frac{p}{n+\eta_1}\Bigr)_{n-1}\right\},
\]
where $p=(\eta_1-\tfrac12)(\eta_2-\tfrac12)$, with the rate of convergence given by Theorem~\ref{thm:fixed}. For $\eta_1=\eta_2$ this is the series of \cite{SahaSinha}. Choosing the shift equal to the number of terms turns it into a geometrically convergent sequence.

\begin{theorem}\label{thm:piSS}
For $N\ge1$ let
\begin{equation}\label{eq:SN}
S_N=4+\sum_{n=1}^{N}\frac1{n!}\left(\frac1{n+N}-\frac{4}{2n+1}\right)\left(\frac{(2n+1)^2}{4(n+N)}-n\right)_{n-1}.
\end{equation}
Then
\begin{equation}\label{eq:SNbound}
|\pi-S_N|<\frac{2^{1-N}}{N}\qquad(N\ge1),
\end{equation}
and, as $N\to\infty$,
\begin{equation}\label{eq:SNasym}
\pi-S_N=-\frac{3\sqrt2}{\sqrt\pi\,(5-2\sqrt2)}\Bigl((\sqrt2-1)\cos\frac{\pi N}2-\sqrt2\,\sin\frac{\pi N}2+o(1)\Bigr)\,\frac{2^{-N}}{N^{5/2}} .
\end{equation}
\end{theorem}

\begin{proof}
$S_N$ is the partial sum $M_N(-\tfrac12,-\tfrac12)$ of Theorem~\ref{thm:propshift} with $\kappa=1$, and \eqref{eq:SNasym} is \eqref{eq:propshift} with \eqref{eq:Lambda1} and $\varphi_N=\pi(N+1)/2$. For \eqref{eq:SNbound} we use \eqref{eq:Rab}. Here $c=\tfrac14-N$, so for $n>N$
\[
a_n=\frac{n^2-N+\tfrac14}{n+N},\qquad b_n=\frac{Nn+N-\tfrac14}{n+N},
\]
and both are increasing in $n$. Their values at $n=N+1$ are $\tfrac N2+\tfrac14+\tfrac1{2N+1}$ and $\tfrac N2+\tfrac34-\tfrac1{2N+1}$, so $a_n,b_n\ge\tfrac N2+\tfrac14$ for all $n>N$. For $N\ge2$ this gives
\[
\frac{\Gamma(a_n)\Gamma(b_n)}{\Gamma(n)}=\int_0^1x^{a_n-1}(1-x)^{b_n-1}dx\le\int_0^1\bigl(x(1-x)\bigr)^{N/2-3/4}dx\le4^{3/4-N/2}=2^{3/2-N}.
\]
By \eqref{eq:Rab}, $|R_n(t_n)|\le2^{3/2-N}/(\pi n)$. The factor $k_n=(n+N)^{-1}-4(2n+1)^{-1}$ satisfies $|k_n|<2/n$, and $\sum_{n>N}n^{-2}<1/N$. Therefore $|\pi-S_N|<2^{5/2}\pi^{-1}\,2^{-N}/N<2^{1-N}/N$, using only $\pi>3$. For $N=1$ the claim is $|\pi-\tfrac{19}6|<1$.
\end{proof}

The first values are $S_1=\tfrac{19}{6}$, $S_2=\tfrac{1997}{640}$, $S_3=\tfrac{2282051}{725760}$ and $S_4=\tfrac{138416087}{44040192}=3.142949\dots$. By \eqref{eq:SNasym} the sign of $\pi-S_N$ is eventually periodic in $N$ with period four, and $2^NN^{5/2}|\pi-S_N|$ tends to $0.4566$ for even $N$ and to $1.5588$ for odd $N$.

\subsection{Interpolation on a hyperbola}
Fix an integer $k\ge1$ and put $p=(2k-1)/4$. On the hyperbola $(s+1)(t+1)=p$ write $y=-(s+t+2)$. By Corollary~\ref{cor:onevar} with $\eta=1$,
\begin{equation}\label{eq:Fy}
M(s,t)=\cM(y):=\frac1{y+\lambda_0}-\sum_{n\ge1}\frac{w_n}{y+\lambda_n},
\end{equation}
where
\[
\lambda_n=n+1+\frac{p}{n+1},\qquad w_n=\Bigl(1-\frac{p}{(n+1)^2}\Bigr)\frac{\bigl(p/(n+1)\bigr)_{n-1}}{n!}.
\]
Besides the poles $y=-\lambda_n$, two kinds of points on this hyperbola matter.
\begin{itemize}
\item At $(s,t)=\bigl(-j-2,\,-1-p/(j+1)\bigr)$, $j\ge0$, we have $y=\lambda_j$ and the amplitude is rational:
\begin{equation}\label{eq:nodes}
\cM(\lambda_j)=\frac{(j+1)!}{\bigl(1+p/(j+1)\bigr)_{j+3}} .
\end{equation}
\item At $(s,t)=(-\tfrac32,-k-\tfrac12)$ we have $y=k$ and
\begin{equation}\label{eq:target}
\cM(k)=\frac{\pi\,(\tfrac12)_k}{2\,(k+2)!} .
\end{equation}
For $k=1$ the hyperbola also contains $(-\tfrac12,-\tfrac12)$, where $y=-1$ and $\cM(-1)=\pi$.
\end{itemize}
The numbers $\lambda_j$ are pairwise distinct, because $\lambda_i=\lambda_j$ with $i\ne j$ would force $(i+1)(j+1)=p$, which is not an integer. For $N\ge0$ and $J\ge1$ let $\cM_N(y)$ be the sum \eqref{eq:Fy} through $n=N$ and
\begin{equation}\label{eq:FNJ}
\cM_{N,J}(y)=\cM_N(y)+\sum_{j<J}\Bigl(\cM(\lambda_j)-\cM_N(\lambda_j)\Bigr)\prod_{\substack{i<J\\ i\ne j}}\frac{y-\lambda_i}{\lambda_j-\lambda_i}.
\end{equation}
Thus $\cM_{N,J}$ uses the poles and residues of the first $N$ levels and corrects them by polynomial interpolation of the remainder at $J$ points where the amplitude is known exactly. It is a rational number for rational $y$.

\begin{theorem}\label{thm:interp}
Let $k\ge1$, $N\ge0$ and $J\ge1$ be integers.
\begin{enumerate}
\item[(a)] For $y\notin\{-\lambda_n\}$,
\begin{equation}\label{eq:interr}
\cM_{N,J}(y)-\cM(y)=\prod_{j<J}(\lambda_j-y)\ \sum_{n>N}\frac{w_n}{(y+\lambda_n)\prod_{j<J}(\lambda_n+\lambda_j)} .
\end{equation}
\item[(b)] If $(N+2)^2>p$, then $w_n>0$ for all $n>N$. Hence for real $y>-\lambda_{N+1}$ that is not one of the poles $-\lambda_0,\dots,-\lambda_N$, the error \eqref{eq:interr} has the sign of $\prod_{j<J}(\lambda_j-y)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\lambda>0$ and $\chi(y)=\prod_{j<J}(\lambda_j-y)/(\lambda_j+\lambda)$. Then $1-\chi$ is a polynomial of degree at most $J$ that vanishes at $y=-\lambda$, so $(1-\chi(y))/(y+\lambda)$ is a polynomial of degree less than $J$. It equals $1/(\lambda_j+\lambda)$ at every node $\lambda_j$. Hence it is the interpolation polynomial of $1/(y+\lambda)$ at the nodes, and the interpolation error is $\chi(y)/(y+\lambda)$. Apply this with $\lambda=\lambda_n$ to each term of $\cM-\cM_N=-\sum_{n>N}w_n/(y+\lambda_n)$. The series converges absolutely at $y$ and at each node, and interpolation is a finite linear combination of point evaluations. (b) The formula for $w_n$ shows that $w_n>0$ as soon as $(n+1)^2>p$. If $(N+2)^2>p$, the numbers $\lambda_n$ increase for $n>N$, so that $y+\lambda_n>0$ there, and $\lambda_n+\lambda_j>0$ always.
\end{proof}

On the hyperbola with $k=1$, that is $(s+1)(t+1)=\tfrac14$, the nodes $\lambda_n=n+1+1/(4(n+1))$ increase, and all the factors in \eqref{eq:interr} are positive at $y=\pm1$.

\begin{corollary}[fixed hyperbola]\label{cor:fixedhyp}
Let $k=1$, and for integers $N\ge0$ and $J\ge1$ let $U_{N,J}=\cM_{N,J}(-1)$ and $V_N=24\,\cM_{N,N}(1)$.
\begin{enumerate}
\item[(a)] $U_{N,J}>\pi$, and $U_{N,J}$ decreases strictly in $N$ and in $J$.
\item[(b)] With $\Delta=U_{N,J}-U_{N,J+1}>0$,
\[
U_{N,J}-\frac{\lambda_{N+1}+\lambda_J}{\lambda_{N+1}-1}\,\Delta<\pi<U_{N,J+1}.
\]
\item[(c)] $U_{N,N}-\pi\sim4^{-N}/(2\sqrt\pi\,N^{5/2})$ as $N\to\infty$.
\item[(d)] Let $N\ge2$, $d=24/(2N+1)^2$ and $g=(\lambda_{N+1}-1)/(\lambda_{N+1}+1)$. Then
\[
\frac{V_N-d\,U_{N,N}}{1-d}<\pi<\frac{V_N-dg\,U_{N,N}}{1-dg},
\]
and the two errors are asymptotic to $6\pi^{-1/2}\,4^{-N}N^{-11/2}$ and $6\pi^{-1/2}\,4^{-N}N^{-13/2}$.
\item[(e)] More generally, let $-\lambda_1<y<\lambda_0$ be real, $y\ne-\lambda_0$, and $r_\pm=\tfrac12\bigl(y\pm\sqrt{y^2-1}\bigr)$. Then $\cM_{N,N}(y)>\cM(y)$ and
\[
\cM_{N,N}(y)-\cM(y)\sim\frac{\sqrt\pi}{8\,\Gamma(1-r_+)\,\Gamma(1-r_-)}\;4^{-N}\,N^{-y-7/2}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
By \eqref{eq:interr}, $U_{N,J}-\pi=\sum_{n>N}\alpha_n\prod_{j<J}\theta_{n,j}$ with $\alpha_n=w_n/(\lambda_n-1)>0$ and $\theta_{n,j}=(1+\lambda_j)/(\lambda_n+\lambda_j)\in(0,1)$. This proves (a). Subtracting the errors for $J$ and $J+1$,
\[
\Delta=\sum_{n>N}\alpha_n\prod_{j<J}\theta_{n,j}\cdot\frac{\lambda_n-1}{\lambda_n+\lambda_J}.
\]
The last fraction increases with $n$ and is less than one. Bounding it below by its value at $n=N+1$ gives $U_{N,J}-\pi<\Delta\,(\lambda_{N+1}+\lambda_J)/(\lambda_{N+1}-1)$, which is the lower bound in (b). The upper bound is (a).

(c) Write $x=n+1$. From $1+\lambda_j=(2j+3)^2/(4(j+1))$ and $\lambda_n+\lambda_j=(x+j+1)(4x(j+1)+1)/(4x(j+1))$,
\[
\prod_{j<N}\theta_{n,j}=\frac{(\tfrac32)_N^{\,2}}{(x+1)_N\,\bigl(1+\tfrac1{4x}\bigr)_N},\qquad \alpha_n=\frac{2x+1}{x(2x-1)}\cdot\frac{\bigl(\tfrac1{4x}\bigr)_{n-1}}{n!}=\frac{1}{4n^4}\Bigl(1+O\Bigl(\frac{\log n}{n}\Bigr)\Bigr).
\]
Let $e_i$ be the term $n=N+1+i$ of the error. Stirling's formula gives $e_0\sim4^{-N}/(4\sqrt\pi\,N^{5/2})$. For fixed $i$,
\[
\frac{e_i}{e_0}=\bigl(1+o(1)\bigr)\,\frac{(N+3)_N}{(N+3+i)_N}=\bigl(1+o(1)\bigr)\prod_{l<i}\frac{N+3+l}{2N+3+l}\ \longrightarrow\ 2^{-i}.
\]
Moreover $(N+3)_N/(N+3+i)_N\le\exp\bigl(-iN/(2N+i+2)\bigr)$, which is at most $e^{-i/4}$ for $i\le N$ and at most $(4/5)^{N-2}\bigl((2N+2)/(2N+2+i)\bigr)^2$ for $i>N$, while the remaining factors of $e_i/e_0$ are bounded. By dominated convergence $\sum_ie_i\sim2e_0$.

(d) By \eqref{eq:interr} at $y=1$ and $\lambda_j-1=(2j+1)^2/(4(j+1))$, the term $n$ of $V_N-\pi$ equals the term $n$ of $U_{N,N}-\pi$ times
\[
24\,\frac{\lambda_n-1}{\lambda_n+1}\prod_{j<N}\Bigl(\frac{2j+1}{2j+3}\Bigr)^2=d\,g_n,\qquad g_n=\frac{\lambda_n-1}{\lambda_n+1}.
\]
Since $g=g_{N+1}\le g_n<1$, we get $dg\,(U_{N,N}-\pi)<V_N-\pi<d\,(U_{N,N}-\pi)$, and $d<1$ for $N\ge2$. Solving for $\pi$ gives the two bounds. Their errors are $d\,(U_{N,N}-\pi)(1-\mu)/(1-d)$ and $d\,(U_{N,N}-\pi)(\mu-g)/(1-dg)$, where $\mu$ is the average of $g_n$ with weights proportional to $e_i$. By the limits and the domination in (c), $N(1-\mu)\to2$ and $N^2(\mu-g)\to2\sum_{i\ge0}i\,2^{-i-1}=2$, and $d\sim6/N^2$.

(e) The sign is Theorem~\ref{thm:interp}(b). Since $(j+1)(\lambda_j-y)=(j+1-r_+)(j+1-r_-)$ and $(j+1)(\lambda_j+1)=(j+\tfrac32)^2$, the term $n$ of the error at $y$ equals the term $n$ of $U_{N,N}-\pi$ times
\[
\frac{\lambda_n-1}{\lambda_n+y}\cdot\frac{(1-r_+)_N\,(1-r_-)_N}{(\tfrac32)_N^{\,2}} .
\]
The first factor tends to one uniformly in $n>N$. By \eqref{eq:gratio} the second is asymptotic to $\tfrac\pi4N^{-y-1}/(\Gamma(1-r_+)\Gamma(1-r_-))$, and this gamma product is positive, because its arguments are positive numbers or complex conjugates. Now use (c).
\end{proof}

For example $U_{1,1}=\tfrac{41}{13}$, $U_{2,2}=\tfrac{5531}{1760}$ and $U_{3,3}=\tfrac{107321}{34160}=3.141715\dots$, and (b) with $N=J=2$ gives
\[
\frac{429259}{136640}<\pi<\frac{33059443}{10521280},\qquad\text{that is}\qquad 3.14153<\pi<3.14216 .
\]

Part (e) gives an upper bound for the amplitude for all real $y$ between the pole at level one and the first interpolation node. For $|y|<1$ the corresponding points of the hyperbola have complex conjugate $s$ and $t$. The values $y=\pm1$ are the only ones in this interval at which $s$ and $t$ are both half-integers, so that the amplitude is a rational multiple of $\pi$. For fixed $J$ the same computation gives the algebraic rate $U_{N,J}-\pi\sim\prod_{j<J}(1+\lambda_j)\,N^{-J-3}/(4(J+3))$. For $J=1$ and $N\to\infty$ this is the series
\[
\pi=\frac{434}{117}-9\sum_{n\ge1}\frac{(2n+3)\,\bigl(\tfrac1{4(n+1)}\bigr)_{n-1}}{n!\,(2n+1)(n+2)(4n+5)},
\]
whose partial sums decrease to $\pi$ with error asymptotic to $9/(64N^4)$.

On a fixed hyperbola with $J=N$ the rate is $4^{-N}$. It improves if the hyperbola is chosen depending on $N$, in such a way that the point at which $\pi$ is evaluated lies in the middle of the interpolation nodes.

\begin{corollary}[hyperbola depending on $N$]\label{cor:hypN}
Let $k\ge1$, $N\ge1$ and $J\ge\max(1,k-1)$ be integers with $2k-1\le4(N+2)$, and let
\[
P=\frac{2\,(k+2)!}{(\tfrac12)_k}\,\cM_{N,J}(k),
\]
formed on the hyperbola $(s+1)(t+1)=(2k-1)/4$. Then
\begin{equation}\label{eq:hypN}
0<(-1)^{k-1}(P-\pi)\le\frac{(k+2)!\,(\tfrac12)_J\,(\tfrac12)_{J-k+1}\,N!}{(J+1)!\,(N+k+2)\,(N+J+1)!}.
\end{equation}
In particular, for even $N\ge2$, $k=\tfrac N2+1$ and $J=N$, the number $P=P_N$ satisfies
\begin{equation}\label{eq:eight}
\frac{8^{-N}}{70\,N(N+1)}\ \le\ (-1)^{N/2}\,(P_N-\pi)\ \le\ \frac{(N+4)(N+6)}{12\,(N+1)(2N+1)}\,8^{-N}<\frac{8^{-N}}{3}.
\end{equation}
\end{corollary}

\begin{proof}
By \eqref{eq:target}, $P-\pi$ is $2(k+2)!/(\tfrac12)_k$ times the error \eqref{eq:interr} at $y=k$. The factorization $\lambda_j-k=(j+\tfrac12)(j+\tfrac32-k)/(j+1)$ gives
\[
\prod_{j<J}(\lambda_j-k)=\frac{(\tfrac12)_J}{J!}\,\bigl(\tfrac32-k\bigr)_J=(-1)^{k-1}\,\frac{(\tfrac12)_J\,(\tfrac12)_{k-1}\,(\tfrac12)_{J-k+1}}{J!},
\]
and $w_n>0$ for $n>N$ by Theorem~\ref{thm:interp}(b). This gives the sign. For the upper bound let $n>N$ and $\varepsilon=p/(n+1)\le1$. Then $(\varepsilon)_{n-1}\le\varepsilon\,(n-1)!$, so $w_n\le p/(n(n+1))$. Also $\lambda_n+\lambda_j\ge n+j+2$ and $k+\lambda_n\ge n+1+k$. Hence the sum in \eqref{eq:interr} is at most
\[
\frac{p}{N+k+2}\sum_{n>N}\frac{(n-1)!}{(n+J+1)!}=\frac{p}{N+k+2}\cdot\frac{N!}{(J+1)\,(N+J+1)!},
\]
by telescoping. Since $p\,(\tfrac12)_{k-1}/(\tfrac12)_k=\tfrac12$, this proves \eqref{eq:hypN}. For $k=\tfrac N2+1$ and $J=N$ the right side of \eqref{eq:hypN} simplifies, by $(\tfrac12)_i=(2i)!/(4^i\,i!)$, to the upper bound in \eqref{eq:eight}, which is at most $\tfrac4{15}\,8^{-N}$. For the lower bound keep only the term $n=N+1$ and use $(\varepsilon)_{n-1}\ge\varepsilon\,(n-2)!$, $1-p/(n+1)^2\ge\tfrac{15}{16}$, $k+\lambda_n\le2n+2$ and $\prod_{j<J}(\lambda_n+\lambda_j)\le(J+1)\,(n+J+1)!/(n+1)!$. The last inequality holds because $1+p/((n+1)(j+1))\le(j+2)/(j+1)$. The term is then at least $45/(128N(N+1))$ times the upper bound, which is at least $8^{-N}/24$.
\end{proof}

For example, $k=2$ and $N=J=2$ give $P_2=\tfrac{4946}{1575}=3.14032$, below $\pi$. The choice $k=3$, $N=J=4$ gives $P_4=\tfrac{60982813}{19411392}=3.1415992$, above $\pi$ by $6.5\times10^{-6}$. More nodes help further: for $J=cN$ with fixed $0<c\le4$ and $k\approx J/2$ the bound \eqref{eq:hypN} decays like $\bigl(2^{-c}c^c/(1+c)^{1+c}\bigr)^N$, which is $27^{-N}$ for $c=2$.

\subsection{Closed-string sums at half-integer transfer}
Let $r\ge1$ be an integer and $\tau=\tfrac12-r$. Put $h_i=\sum_{l<i}(l+\tfrac12)^{-2}$ and, for $n\ge0$,
\begin{equation}\label{eq:terms}
\varpi_n=\frac{2\,(\tfrac12)_r^{\,2}}{(2r-1)!}\Bigl(\frac{(\tau)_n}{n!}\Bigr)^2\Bigl(h_r+\sum_{j<n}\frac1{(\tau+j)^2}\Bigr).
\end{equation}
For $n\ge1$ we have $(\tau)_n/n!=\tau R_n(\tau)$, and the inner sum is $-\partial_\tau^2\log|(\tau)_n|$. So $\varpi_n$ is a constant multiple of the squared residue $R_n(\tau)^2$, weighted by $h_r$ minus the second logarithmic derivative of $\tau R_n(\tau)$ with respect to $\tau$.

\begin{theorem}\label{thm:closedpi}
Let $r\ge1$ be an integer and $\tau=\tfrac12-r$.
\begin{enumerate}
\item[(a)] Every $\varpi_n$ is a positive rational number and $\pi=\sum_{n\ge0}\varpi_n$.
\item[(b)] For $N\ge r$ let $L_{N,r}=\sum_{n\le N}\varpi_n$. Then
\begin{equation}\label{eq:enclosure}
\varpi_{N+1}<\pi-L_{N,r}<\frac{13}{12}\Bigl(1+\frac{N+2}{2r}\Bigr)\varpi_{N+1}.
\end{equation}
\item[(c)] If $r/N\to v\in(0,1)$, then
\[
\lim_{N\to\infty}\bigl(\pi-L_{N,r}\bigr)^{1/N}=4^{-v}\,\rho(v)^2 .
\]
This rate is smallest at $v=\tfrac23$, where it equals $\tfrac19$, and
\begin{equation}\label{eq:729}
\pi-L_{3m,2m}\sim\sqrt{\frac{\pi}{2m}}\;729^{-m}\qquad(m\to\infty).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Gauss's theorem and the reflection formula give, for $|x|<\tfrac12$,
\[
\sum_{n\ge0}\frac{(\tau+x)_n(\tau-x)_n}{(n!)^2}=\frac{\Gamma(2r)}{\Gamma(r+\tfrac12-x)\,\Gamma(r+\tfrac12+x)}=\frac{(2r-1)!\,\cos\pi x}{\pi\prod_{j<r}\bigl((j+\tfrac12)^2-x^2\bigr)} .
\]
The series converges normally near $x=0$, with terms $O(n^{-2r-1})$. Comparing the values and the second derivatives at $x=0$ gives
\[
\sum_{n\ge0}\Bigl(\frac{(\tau)_n}{n!}\Bigr)^2=\frac{(2r-1)!}{\pi\,(\tfrac12)_r^{\,2}},\qquad
\sum_{n\ge0}\Bigl(\frac{(\tau)_n}{n!}\Bigr)^2\sum_{j<n}\frac1{(\tau+j)^2}=\frac{(2r-1)!}{\pi\,(\tfrac12)_r^{\,2}}\Bigl(\frac{\pi^2}{2}-h_r\Bigr).
\]
Adding $h_r$ times the first identity to the second proves (a). The device of differentiating a summation theorem in a parameter is standard \cite{ChuCampbell}.

(b) The lower bound holds because all terms are positive. For $n\ge r$ the inner sum in \eqref{eq:terms} equals $h_r+h_{n-r}$, so $\varpi_n=\varsigma_n(2h_r+h_{n-r})$, where $\varsigma_n$ denotes the product of the first two factors in \eqref{eq:terms}. For $i\ge1$ we have $4=h_1\le h_i<5$, because $(l+\tfrac12)^2>l(l+1)$ and $\sum_{l\ge1}1/(l(l+1))=1$. Hence $\varpi_n/\varpi_{N+1}\le\tfrac{13}{12}\,\varsigma_n/\varsigma_{N+1}$ for $n>N$. Finally $\varsigma_{n+1}/\varsigma_n=(1-(r+\tfrac12)/(n+1))^2$, so
\[
\frac{\varsigma_{N+1+i}}{\varsigma_{N+1}}\le\Bigl(\frac{N+2}{N+2+i}\Bigr)^{2r+1},\qquad \sum_{i\ge0}\frac{\varsigma_{N+1+i}}{\varsigma_{N+1}}\le1+\int_0^\infty\Bigl(\frac{N+2}{N+2+x}\Bigr)^{2r+1}dx=1+\frac{N+2}{2r}.
\]

(c) For $n\ge r$, $(\tau)_n=(-1)^r(\tfrac12)_r(\tfrac12)_{n-r}$, and the duplication formula gives
\[
\varpi_n=\frac{4}{\sqrt\pi}\,4^{-r}\,\frac{\Gamma(r+\tfrac12)}{\Gamma(r)}\left(\frac{\Gamma(n-r+\tfrac12)\,\Gamma(r+\tfrac12)}{\pi\,\Gamma(n+1)}\right)^2\bigl(2h_r+h_{n-r}\bigr).
\]
Since $h_i\to\pi^2/2$, Stirling's formula gives, uniformly for $r/N$ in compact subsets of $(0,1)$,
\[
\varpi_N\sim12\sqrt{\frac{\pi r}{N^2}}\,\Bigl(4^{-r/N}\rho(r/N)^2\Bigr)^N .
\]
For fixed $i$, $\varpi_{N+i}/\varpi_N\to(1-v)^{2i}$, and the bound in (b) dominates the tail. Hence $(\pi-L_{N,r})/\varpi_N\to(1-v)^2/(1-(1-v)^2)$, which proves the limit. The logarithmic derivative of $4^{-v}\rho(v)^2$ is $2\log(v/(1-v))-\log4$, which changes sign from negative to positive at $v=\tfrac23$. For $N=3m$ and $r=2m$ the limiting ratio is $\tfrac18$ and $\varpi_{3m}\sim4\sqrt{2\pi/m}\;729^{-m}$, which gives \eqref{eq:729}.
\end{proof}

For $r=1$ the theorem gives $\pi=2+\tfrac12\sum_{n\ge1}R_n(-\tfrac12)^2\bigl(2+\sum_{j=1}^{n-1}(2j-1)^{-2}\bigr)$, which converges like $N^{-2}$. The gain comes from letting the transfer grow with the cutoff. The best choice is $r=2N/3$, and then \eqref{eq:enclosure} implies $\varpi_{N+1}<\pi-L_{N,r}<\tfrac52\varpi_{N+1}$. The smallest instance is $L_{3,2}=\tfrac{3215}{1024}=3.13965$.

\subsection{Comparison}
Table~\ref{tab:pi} compares the four sequences at equal numbers of levels. Asymptotically they gain $0.30$, $0.60$, $0.90$ and $0.95$ decimal digits per level, respectively. The first uses only the residues of $N$ levels. The second and third also use $N$ exact values of the amplitude. The fourth uses the squared residues and their second logarithmic derivatives. None of them competes with the rapidly convergent series for $\pi$ of Ramanujan type. Their interest is that each bound is a statement about the residues of string amplitudes along a curve in the $(s,t)$ plane.
\begin{table}[ht]
\centering
\begin{tabular}{rcccc}
\toprule
$N$ & $\pi-S_N$ & $U_{N,N}-\pi$ & $P_N-\pi$ & $\pi-L_{N,2N/3}$\\
\midrule
$6$ & $\phantom{-}1.3\times10^{-4}$ & $4.8\times10^{-7}$ & $-5.5\times10^{-8}$ & $1.8\times10^{-6}$\\
$12$ & $-3.4\times10^{-7}$ & $2.6\times10^{-11}$ & $\phantom{-}7.8\times10^{-14}$ & $2.3\times10^{-12}$\\
$24$ & $-1.3\times10^{-11}$ & $3.1\times10^{-19}$ & $\phantom{-}4.7\times10^{-25}$ & $5.7\times10^{-24}$\\
$48$ & $-1.2\times10^{-19}$ & $2.1\times10^{-34}$ & $\phantom{-}4.4\times10^{-47}$ & $5.0\times10^{-47}$\\
\bottomrule
\end{tabular}
\caption{Errors of the rational approximations of Theorem~\ref{thm:piSS}, Corollaries~\ref{cor:fixedhyp} and~\ref{cor:hypN}, and Theorem~\ref{thm:closedpi}.}\label{tab:pi}
\end{table}

\section{Concluding remarks}\label{sec:concl}

All statements concern residues that are taken in one channel at fixed transfer, with the transfer specialized afterwards. On a curve that passes through an intersection of two pole lines, the residue of the amplitude restricted to the curve can differ from this value. The results of Section~\ref{sec:curve} depend only on the Taylor series of $f$ at the origin, that is on the behaviour of the curve at high levels: changing finitely many levels leaves every principal part unchanged. At fixed angle the exchange of $t$ and $w$ preserves every squared residue, so the ambiguity in Theorem~\ref{thm:angle} cannot be removed. The bounds of Theorem~\ref{thm:heavy} are sharp for nonnegative weights on the given pole positions. Further constraints, for instance positivity of the partial-wave coefficients of the residues, can only narrow them. Theorem~\ref{thm:propshift} is proved for equal shifts. Whether unequal shifts proportional to the cutoff can give a base smaller than $\tfrac12$, and whether the closed-string expansions of \cite{Rosengren,BSS} have an analogous optimal choice of the parameter, are open questions.

\end{document}